%% file: P5/main.tex
\documentclass[11pt,a4paper,onecolumn]{amsart}
\usepackage[margin=1.02in,includeheadfoot]{geometry}
\input{preamble}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/certificate/begin}{\crefalias{theorem}{certificate}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/openproblem/begin}{\crefalias{theorem}{openproblem}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/scopefirewall/begin}{\crefalias{theorem}{scopefirewall}}
\AddToHook{env/warning/begin}{\crefalias{theorem}{warning}}

\title[Heegaard realizations and radial comparisons]
{Heegaard realizations of unified WRT invariants and radial comparisons with $\widehat Z$:\\
The Poincar\'e sphere and completion obstructions}
\author{Hao-Yu Sun}
\address{Weinberg Institute, The University of Texas at Austin, 2515 Speedway, C1600, Austin, Texas 78712, USA}
\address{SpaceX, USA}
\email{hkdavidsun@utexas.edu}

\input{ams-metadata}
\begin{document}

\begin{abstract}
We compare Heegaard realizations of the Witten--Reshetikhin--Turaev (WRT)
invariant, Habiro's unified invariant, and homological-block
\(\widehat Z\) series, keeping their distinct coefficient and convergence
domains.  For the Poincar\'e sphere, a genus-two gluing adapted to an
open-book page computes the canonical extended Reshetikhin--Turaev scalar
at every root order \(k\ge2\).  An explicit lift to a joint cyclotomic and
power-series completion then recovers the oriented block, including its
exceptional additive term.  For Heegaard gluings with unimodular
meridian-to-longitude block, finite Gram-matrix sewing and capping realize
Habiro's known unified invariant in arbitrary genus.  Composing this
realization with Murakami's theorem gives a radial comparison on its stated
class of negative-definite unimodular plumbings satisfying its leaf condition.  Completion and nonuniqueness
obstructions explain why root values alone do not determine a disk series;
in particular, the matched-order Bailey polynomials for \(\Sigma(2,3,7)\)
do not form the required compatible cyclotomic sequence.  A separate
rank-one calculation identifies the refined scalar vacuum and its shifted
refinement parameter.
\end{abstract}

\maketitle

\input{sections/00_main_results}
\input{sections/01_conventions}
\input{sections/02_poincare_blocks}
\input{sections/03_poincare_certificate}
\input{sections/04_habiro_descent}
\input{sections/05_radial_comparison}
\input{sections/06_refinement_frontier}
\input{sections/07_output_and_limits}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}

%% file: P5/preamble.tex
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0}}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\hypersetup{
  hypertexnames=false,
  pdfauthor={Haoyu Sun},
  pdftitle={Heegaard realizations of unified WRT invariants and radial comparisons with Z-hat: The Poincaré sphere and completion obstructions},
  pdfsubject={Unified WRT invariants, Heegaard descent, Habiro completion, and radial Z-hat},
  pdfkeywords={ClosedHeegaardDescentRadialZhat2026, Heegaard splitting, WRT invariant, Habiro ring, Ohtsuki series, radial limits, Z-hat, Poincare homology sphere}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{certificate}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{computation}[theorem]{Numerical Check}
\newtheorem{scopefirewall}[theorem]{Remark}
\newtheorem{warning}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\MCG}{\operatorname{MCG}}

\newcommand{\coker}{\operatorname{coker}}

\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\id}{\operatorname{id}}

\newcommand{\Sp}{\operatorname{Sp}}

\crefname{certificate}{Proposition}{Propositions}
\Crefname{certificate}{Proposition}{Propositions}
\crefname{computation}{Numerical Check}{Numerical Checks}
\Crefname{computation}{Numerical Check}{Numerical Checks}
\crefname{scopefirewall}{Remark}{Remarks}
\Crefname{scopefirewall}{Remark}{Remarks}
\crefname{warning}{Remark}{Remarks}
\Crefname{warning}{Remark}{Remarks}
\setlist[enumerate]{itemsep=0.35ex,topsep=0.6ex}
\setlist[itemize]{itemsep=0.35ex,topsep=0.6ex}

%% file: P5/ams-metadata.tex
\subjclass[2020]{Primary 57K31; Secondary 57K16, 13J10}
\keywords{Heegaard splitting, unified WRT invariant, Habiro ring, Ohtsuki series, radial limit}
\hypersetup{pdfkeywords={Heegaard splitting, unified WRT invariant, Habiro ring, Ohtsuki series, radial limit}}

%% file: P5/sections/00_main_results.tex
\section{Introduction}
\label{p5:sec:main-results}

The Poincar\'e sphere provides a concrete benchmark for comparing
Witten--Reshetikhin--Turaev (WRT) invariants computed by Heegaard gluing,
unified closed invariants, and homological-block series.  These objects have
different targets.  A finite-root
Heegaard scalar lies in a root-dependent cyclotomic field.  A unified closed
invariant lies in the Habiro completion
\[
 \widehat{\Z[Q]}_{\mathrm H}
 =\varprojlim_N\Z[Q]/((Q)_N),
\]
where \((Q)_N=\prod_{j=1}^N(1-Q^j)\).  A \emph{disk series} is considered
on the open unit disk \(|Q|<1\); a radial endpoint is its limit along a
radius approaching a root of unity, when that limit exists.  After a branch
of every fractional power is fixed, the Poincar\'e block studied below has
the form
\[
 Q^\Delta f(Q),\qquad f(Q)\in\Z[[Q]],
\]
on the corresponding finite cover of the punctured disk.
Membership in \(\Z[[Q]]\) is a formal condition; convergence on the disk is
a separate analytic property of the block being used.  The word
``holomorphic'' refers to the power-series factor after the displayed
monomial is removed; regularity at $Q=0$ is not asserted for the raw
monomial-prefactored expression.  A disk series itself is stronger data than
all of its radial endpoints.  Finally, an uncontracted boundary state has a
different mathematical role and target from every one of these scalars.
Every theorem below states its
target explicitly.

The disk series belong to the homological-block program originating in the
fivebrane construction of Gukov--Putrov--Vafa
\cite[Section~6.2]{GPPV1602} and the WRT reconstruction conjecture of
Gukov--Pei--Putrov--Vafa \cite[Conjecture~2.1]{GPPV1701}.
Gukov--Manolescu's plumbing and knot-complement formulas
\cite[Sections~3.4, 4.6, and~5--7]{GukovManolescu} provide the concrete
blocks used here.  These disk objects are compared with Habiro's closed
invariant through the specified normalization and radial limit, rather than
by a map identifying their ambient completions.

The same marked Heegaard gluing is read at three successive levels.  Capping
the finite root data produces a cyclotomic scalar; compatible finite scalars
then determine the closed Habiro element; and, only on the stated plumbing
class, an independently defined disk series has a radial endpoint equal to
the corresponding closed scalar.  The uncapped boundary state is the input
before these contractions, not a fourth name for one of the outputs.  This is
a distinction of mathematical type, not an assertion that the three
constructions are interchangeable.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  obj/.style={draw,rounded corners=3pt,inner sep=5pt,align=center},
  arr/.style={-{Latex[length=2mm]},thick},
  noarr/.style={densely dashed,thick},
  every node/.style={font=\small}
]
  \node[obj] (boundary) at (-5.4,0) {uncapped\\boundary state};
  \node[obj] (scalar) at (-1.35,0) {finite-root scalar\\\(\tau_\xi(M)\)};
  \node[obj] (habiro) at (2.2,1.15) {Habiro element\\\(J_M\)};
  \node[obj] (disk) at (2.2,-1.15) {disk-holomorphic series\\\(\widehat Z_\Gamma(Q)\)};
  \draw[arr] (boundary) -- node[above=3pt] {cap} (scalar);
  \draw[arr] (habiro.west) -| (scalar.north);
  \node[font=\scriptsize] at (.35,1.35) {\(\operatorname{Ev}_\xi\)};
  \draw[arr] (disk.west) -| (scalar.south);
  \node[font=\scriptsize,align=center,anchor=north east] at (-.35,-1.35)
    {restricted radial\\endpoint};
  \draw[noarr] (habiro.south) -- node[right=3pt,align=left,font=\scriptsize]
    {no automatic map;\\no radial reconstruction} (disk.north);
\end{tikzpicture}
\caption{The three closed-output types and the uncapped input.  A cap produces
the finite scalar; a Habiro element specializes to it; and, on the stated
plumbing class, an independently defined disk series has the prescribed radial
endpoint.  The dashed segment is not an arrow.}
\label{p5:fig:output-separation}
\end{figure}

Let
\[
 M_\phi=H_g^-\cup_\phi H_g^+,
 \qquad
 \phi_*=\begin{pmatrix}A_\phi&B_\phi\\C_\phi&D_\phi\end{pmatrix}
 \in\Sp_{2g}(\Z)
\]
in the meridian-column convention fixed in
\cref{p5:ch:problem-conventions}.  The first headline result records a
Heegaard realization of Habiro's closed invariant.  Existence, uniqueness,
and root specialization of that invariant are imported from Habiro; the
contribution here is the presentation-level Gram/cap realization and its
extension to arbitrary Heegaard genus.

Here an \emph{integral homology sphere} (IHS) is a closed oriented
three-manifold with the same integral homology as \(S^3\).
The finite-level construction uses a topological quantum field theory
(TQFT), with its Reshetikhin--Turaev (RT) framing or weight extension.
\emph{Gram sewing} means contracting two pairing kernels with the inverse
matrix of their finite-dimensional pairing.  We call the construction
\emph{polarized} only to indicate that the state space and its algebraic
dual are kept separate.

The proof of the closed construction follows four steps.  First, the Heegaard
matrix condition identifies the integral-homology-sphere locus.  Second,
finite polarized Gram sewing makes the capped root scalar independent of the
chosen handlebody coordinates.  Third, Habiro's established theorem identifies
the compatible finite scalars with the unified invariant.  Finally, successive polynomial lifts
give the simultaneous root and Ohtsuki approximants, while the theorem's
exclusions keep the result at the closed-scalar level.

\begin{theorem}[Heegaard cap and Gram realization]
\label{p5:thm:headline-habiro}
For every finite genus $g$ and every Heegaard word $\phi$ with
$C_\phi\in\operatorname{GL}_g(\Z)$, the closed manifold $M_\phi$ is an
integral homology sphere.  At every finite set of odd primes $p\ge5$, the
polarized finite TQFT kernels obey exact Gram sewing.  After the two
handlebody boundaries are capped, the resulting scalar is invariant under
handlebody double-coset moves, complete fusion-coordinate changes, and
Heegaard stabilization.  Under Habiro's established existence,
specialization, and uniqueness theorems, this scalar is the primitive
odd-prime specialization of $J_{M_\phi}$.  Thus the marked Heegaard
presentation gives a Gram/cap realization of Habiro's known closed
invariant.
No clause constructs a non-IHS block vector, an uncontracted all-root state,
or a monomial-prefactored disk object on a fixed cover.
\end{theorem}

\begin{proof}
 The matrix condition first identifies the closed integral-homology-sphere
locus.  Finite polarized Gram sewing then makes the capped scalar independent
of the allowed handlebody choices.  The closed-cap comparisons in the
companion paper on integral root fibers and closed factorizations
\cite{IntegralRootFibresClosedFactorizations2026} identify
that scalar with the root specialization of Habiro's closed invariant.  Each
stage remains a closed scalar construction.

The theorem on Heegaard homological data in the companion paper on marked
Heegaard boundary modules \cite[Theorem~2.5]{MarkedHeegaardBoundaryModules2026}
and its consequences here are
\cref{p5:cor:heegaard-ihs-gate,p5:prop:c-block-double-coset}.  Finite-stage
perfectness, Gram sewing, and capped invariance are
\cref{p5:prop:finite-polarized-perfectness,p5:thm:finite-gram-sewing,p5:thm:finite-root-capped-heegaard}.
The exact closed-cap interfaces are
\cref{p5:prop:pure-habiro-vacuum-interface,p5:prop:gns-operational-agreement-interface}.
They apply here because unimodularity puts the closed manifold on the
IHS locus and the comparison uses the raw empty-skein domain.
The exclusions are proved by the scope statements following those results.
\end{proof}

Habiro's existence, uniqueness, injectivity, root specialization, and
truncation properties are attributed inputs \cite{Habiro}, not additional
new clauses of Theorem~\ref{p5:thm:headline-habiro}.  Their use in the present
normalizations is recorded in
\cref{p5:thm:arbitrary-genus-habiro-descent,p5:cor:habiro-topological-descent,%
p5:lem:successive-habiro-lifting,p5:thm:common-cyclotomic-ohtsuki-approximants}.

The exact Poincar\'e sphere supplies a convention-sensitive benchmark in
which the finite and disk coordinates are linked by extra, manifold-specific
data.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  v/.style={circle,draw,minimum size=7.5mm,inner sep=0pt,font=\small},
  every path/.style={thick}
]
  \node[v] (a1) at (0,0) {\(-2\)};
  \node[v] (a2) at (1.15,0) {\(-2\)};
  \node[v] (a3) at (2.30,0) {\(-2\)};
  \node[v] (a4) at (3.45,0) {\(-2\)};
  \node[v] (a5) at (4.60,0) {\(-2\)};
  \node[v] (a6) at (5.75,0) {\(-2\)};
  \node[v] (a7) at (6.90,0) {\(-2\)};
  \node[v] (b) at (2.30,1.15) {\(-2\)};
  \draw (a1)--(a2)--(a3)--(a4)--(a5)--(a6)--(a7);
  \draw (a3)--(b);
\end{tikzpicture}
\caption{The negative-\(E_8\) plumbing graph.  Every
vertex has weight \(-2\), and the orientation convention used throughout is
\(P=\partial(-E_8)=\Sigma(2,3,5)\).  The drawing adds no extra edge
orientation, framing convention, or numerical invariant.}
\label{p5:fig:negative-e8-plumbing}
\end{figure}

The benchmark is visible in the principal block
\(\widehat Z_0(P;Q)=Q^{-3/2}\bigl(2-A(Q)\bigr)\), where the periodic series
\(A(Q)\) is defined in
Section~\ref{p5:ch:corrected-poincare-target}.  This display is a guide to the closed Poincar\'e construction: the additive
endpoint and the root/cover conventions are part of the theorem, not details
that can be reconstructed from residue classes alone.

The Poincar\'e realization has four ingredients.  The marked ribbon diagram fixes the
orientation independently.  The page-adapted genus-two gluing supplies the
canonical finite RT scalar.  The separate five-chain coordinates provide only
the stated finite numerical checks.  The joint-completion argument then
identifies the distinguished Habiro component and its disk compression,
including the exceptional additive endpoint.

\begin{theorem}[Poincar\'e gluing and joint Habiro/disk realization]
\label{p5:thm:headline-poincare}
Let $P=\partial(-E_8)=\Sigma(2,3,5)$ with the orientation and root branches
of \cref{p5:eq:poincare-orientation-dictionary}.  The page-adapted genus-two
self-gluing decomposition and the canonical extended RT functor give
$\tau_k(P)$ for every $k\ge2$.  The resulting Habiro component has the
distinguished compatible Habiro/disk lift whose disk compression is
\[
 \widehat Z_0(P;Q)=Q^{-3/2}\bigl(2-A(Q)\bigr).
\]
The additive endpoint $2Q^{1/120}$ is part of the proof and cannot be
recovered by reducing residue classes modulo $60$ alone.
\end{theorem}

\begin{proof}
 The marked ribbon diagram fixes the oriented finite input, while the
page-adapted self-gluing supplies the canonical all-level scalar.  The joint
completion argument connects the closed scalar to the displayed disk
compression and retains the exceptional endpoint.

The oriented block and exceptional endpoint are
\cref{p5:thm:correct-poincare-blocks,p5:prop:poincare-endpoint}.  The marked
ribbon diagram is established in
\cref{p5:prop:P-ribbon-reconstruction,p5:cert:marked-P-diagram}; the independent
page-adapted self-gluing is \cref{p5:cert:P-page-self-gluing}.  The all-$k$
canonical TQFT/gluing equality is
\cref{p5:thm:P-finite-WRT}; it is not inferred from the finite validation
table.
The distinguished lift and its disk
compression are \cref{p5:thm:P-joint-compression}.  Their explicit
composition is written out in the proof of
\cref{p5:thm:closed-P-certificate}.
\end{proof}

The separate Arthamonov--Shakirov five-chain/theta coordinates are not part
of the headline theorem's conclusion.  Their exact relative Maslov weight
and finite residual test are recorded in
\cref{p5:comp:P-finite-AS-coordinate-validation}; the missing all-level
page-cap-to-theta and canonical-operator identifications are stated in
\cref{p5:firewall:P-page-theta-dictionary,p5:firewall:P-AS-root-dictionary}.

The disk-side comparison is the attributed composition of the Heegaard
realization with Murakami's radial theorem in exactly its stated plumbing
range.  After matching the WRT, plumbing-block, and radial conventions, we
apply that theorem on the stated negative-definite plumbing class and compose
the endpoint identity with arbitrary-genus Habiro descent.  No general
radial comparison outside this class is asserted.  Write
\(\zeta_n=e^{2\pi i/n}\), let \(\operatorname{Ev}_\xi\) denote evaluation
of a Habiro element at \(\xi\), and let
\(\operatorname{Rad}_{Q\to\zeta_k}\) denote the limit along
\(Q=\zeta_ke^{-t}\), \(t\downarrow0\), with lifted logarithm
\(2\pi i/k-t\).

\begin{theorem}[Restricted radial comparison]
\label{p5:thm:headline-radial}
Let $\Gamma$ be a negative-definite unimodular plumbing tree such that
\[
 |\overline v|+2-\deg(v)>0
 \qquad\text{for every }v\in V_{\ge3}.
\]
Here \(V_{\ge3}\) consists of vertices of degree at least three, and
\(\overline v\) is the set of leaves adjacent to \(v\).
For every orientation-preserving identification
$M_\phi\cong M(\Gamma)$ and every $k\ge3$,
\[
 \operatorname{Rad}_{Q\to\zeta_k}\widehat Z_\Gamma(Q)
 =2(\zeta_{2k}-\zeta_{2k}^{-1})
  \operatorname{Ev}_{\zeta_k}J_{M_\phi}.
\]
At odd primes this Habiro evaluation is the normalized capped Heegaard
scalar in every genus.
\end{theorem}

\begin{proof}
 Match the finite WRT, plumbing-block, and radial normalizations first.  The
restricted plumbing theorem supplies the radial endpoint identity, and Habiro
descent identifies its finite side with the closed Heegaard scalar.  The
plumbing and unimodularity hypotheses therefore remain visible at the point
where the comparison is used.

The exact source theorem and both normalization bridges are
\cref{p5:lem:wrt-convention-bridge,p5:lem:plumbing-block-convention-bridge,p5:thm:murakami-radial-source}.
Their composition with \cref{p5:thm:arbitrary-genus-habiro-descent} is
\cref{p5:thm:heegaard-habiro-zhat-radial}.
\end{proof}

The comparison is sharp in two different senses.  The raw matched-order
Bailey polynomials for $\Sigma(2,3,7)$ do not form a Habiro-projective tower
(\cref{p5:thm:raw-bailey-not-projective}); and root endpoints do not
determine a disk series
(\cref{p5:prop:radial-endpoints-nonunique,p5:cor:no-global-habiro-disk-map}).
The only positive refined statement in this paper is the scalar identity of
\cref{p5:scalar-refined-vacuum} and the formal algebra of
\cref{p5:split-refined-coefficients}.  The refined state-space rank and the
arbitrary-genus refined modular functor are not claimed.

\subsection*{Relation to previous work}

The geometric and finite-TQFT inputs are the marked Poincar\'e diagram,
open-book, page-adapted self-gluing, and five-chain results of
\cite{KashaevVirelizier,GMT,BakerHoffman,Plamenevskaya,LOT,ArthamonovShakirov},
and the finite TQFT gluing and capped-scalar formalism of
\cite{BHMV95,GilmerMasbaumLattices,AlagicLo}.  The completion and q-series
comparison uses Habiro's unified invariant and its injectivity and
specialization theorems \cite{Habiro}, the oriented
plumbing blocks of \cite{GukovManolescu}, the Poincar\'e strange identity of
\cite{Hikami2005}, the radial theorem of \cite{Murakami}, the Bailey identity
of \cite{LovejoyOsburnStorzer}.  Murakami's later theorem
\cite[Theorem~1.2]{MurakamiGPPV2024} treats the weighted radial combination
for general negative-definite plumbing trees, without asserting all
individual block limits.  Section~\ref{p5:chap:zhat-radial-comparison} explains
this broader result; the comparison proved here retains the earlier
unimodular, leaf-restricted hypotheses.  The homology and obstruction results come
from the marked boundary-module construction
\cite{MarkedHeegaardBoundaryModules2026}; the closed-cap comparisons come
from the integral-root-fiber construction
\cite{IntegralRootFibresClosedFactorizations2026}.
This paper does not reprove
these inputs.  Its contribution is to organize the finite
polarized Gram/cap calculation, prove the Poincar\'e joint completion and its
compression by the Chinese remainder theorem and cyclotomic divisibility,
pass from arbitrary-genus capped scalars to one
Habiro invariant, prove the two convention bridges, compose them with the
restricted radial theorem, and isolate the Bailey, completion-map, and
refined scope boundaries.  The finite coordinate calculations remain checks
on the displayed formulas, and no claim of novelty is inferred merely from
this composition.

%% file: P5/sections/01_conventions.tex

\section{The Heegaard problem and fixed conventions}
\label{p5:ch:problem-conventions}

The closed invariant begins with a Heegaard gluing and a finite-root state
space.  This section fixes the orientation, marking, symplectic convention,
and normalization denominator before the paper passes to Habiro or disk
coordinates.

\subsection{The problem}

Let $H_g$ be an oriented genus-$g$ handlebody and let
$\Sigma_g=\partial H_g$.  Write \(\operatorname{MCG}(\Sigma_g)\) for the
orientation-preserving mapping class group.  With the incoming handlebody
orientation reversed, as in \(H_g^-\cup_\phi H_g^+\), we abbreviate the
Heegaard gluing by
\begin{equation}
  M_\phi=H_g\cup_\phi H_g,
  \qquad \phi\in\operatorname{MCG}(\Sigma_g).
  \label{p5:eq:heegaard-splitting}
\end{equation}
At a root of unity, a modular tensor category assigns a state space to
$\Sigma_g$, a handlebody vector to $H_g$, and a projective mapping-class
operator to $\phi$.  After the extended-mapping-class or framing lift is
fixed, the closed invariant is a calibrated matrix element
\begin{equation}
  \tau_k(M_\phi)
  =
  \frac{\langle v_{H_g},\rho_k(\phi)v_{H_g}\rangle}
       {\langle v_{H_g},\rho_k(\phi_{S^3})v_{H_g}\rangle}.
  \label{p5:eq:finite-heegaard-amplitude}
\end{equation}
Here \(v_{H_g}\) is the handlebody state, \(\rho_k\) is the lifted
mapping-class action, and \(\phi_{S^3}\) is a gluing giving \(S^3\) in the
same normalization.  The denominator is part of the convention: a bare vacuum matrix element is
not automatically normalized by $\tau_k(S^3)=1$.

The harder question is not the finite TQFT statement.  It is to determine
when closed Heegaard data have a cyclotomic lift and when that lift can be
compared with an independently defined monomial-prefactored series on a
fixed cover of the punctured disk.  The two
completions are not identified.  Any comparison must retain the information
discarded by the homological action and recover the correct framing and
orientation \cite{GPPV1602,GPPV1701}.

It is useful to separate four layers from the outset.
\begin{enumerate}
  \item The \emph{marked geometry} consists of two cut systems, their
  embeddings and surface framings, and a representative of the relevant
  handlebody double coset.
  \item The \emph{homological data} consist of the symplectic action and
  the finite linking module.
  \item The \emph{nonabelian operator} is assembled from twists and
  recouplings in a trivalent-spine basis; in genus two its local kernels are
  quantum $6j$ symbols.
  \item The \emph{completion and cap} first produce a closed cyclotomic
  scalar.  Disk data enter only through a separate comparison theorem.
\end{enumerate}
Agreement at only one layer never substitutes for the remaining layers.
In particular, a balanced group presentation is not a marked Heegaard
diagram, a symplectic matrix is not a mapping class, and all root-of-unity
values do not by themselves determine such a fixed-cover disk function.

The marked gluing and spine determine the finite-root calculation; the
homological data identify the integral-homology-sphere locus used for the
Habiro lift considered here.  The later plumbing and radial hypotheses then compare that scalar
with an independently defined disk series.  Thus each transition uses
information that the preceding output alone does not retain.

\subsection{Markings and the double-coset ambiguity}

Let $\mathcal H_g\subset\operatorname{MCG}(\Sigma_g)$ be the handlebody
group, consisting of mapping classes that extend over \(H_g\).
Changing either handlebody marking changes a representative $\phi$
without changing the splitting, so the geometric gluing datum naturally
lives in
\begin{equation}
  \mathcal H_g\backslash\operatorname{MCG}(\Sigma_g)/\mathcal H_g.
  \label{p5:eq:handlebody-double-coset}
\end{equation}
There is therefore no canonical word in Dehn twists.  A usable word requires
a chosen surface marking, a chosen trivalent spine, and a convention for
composition.  If $G$ changes the marking, then the coordinate operator is
$\rho(G)^{-1}\rho(\phi)\rho(G)$, together with the corresponding projective
or Maslov correction.  Conjugation by a mapping class extending over a cap
can leave the vacuum amplitude unchanged even though the displayed word
changes.

\begin{definition}[marked Heegaard input]
\label{p5:def:marked-heegaard-input}
A marked input for a computational theorem consists of:
\begin{enumerate}
  \item ordered, oriented cut systems on the two sides of $\Sigma_g$;
  \item enough cyclic-order and intersection-sign data to reconstruct their
  embeddings;
  \item the surface-framing convention;
  \item a trivalent-spine marking of the first handlebody;
  \item an explicit curve-level mapping-class factorization or an equivalent
  marked diagram with explicit reconstruction data.
\end{enumerate}
Free-group words obtained after retracting curves into a handlebody are only
shadows of this input.
\end{definition}

\subsection{Symplectic convention and the linking form}

Choose a symplectic basis
\begin{equation}
  (a_1,\ldots,a_g,b_1,\ldots,b_g)
\end{equation}
in which the $a_i$ bound disks in the first handlebody.  We write the
homological action in blocks as
\begin{equation}
  \phi_*=\begin{pmatrix}A&B\\ C&D\end{pmatrix}
  \in\operatorname{Sp}(2g,\mathbb Z).
  \label{p5:eq:symplectic-blocks}
\end{equation}
The companion boundary-object paper proves the direct column-relation
presentation in its theorem on the homological data of the Heegaard splitting
\cite[Theorem~2.5]{MarkedHeegaardBoundaryModules2026}:
\[
 G_{\rm col}=\mathbb Z^g/C\mathbb Z^g.
\]
For the quadratic coordinates used below, that theorem passes to the canonically
isomorphic row-relation model
\begin{equation}
  H_1(M_\phi;\mathbb Z)\cong
  G_{\rm row}:=\mathbb Z^g/C^T\mathbb Z^g,
  \qquad
  Q_\phi=C^{-1}D\pmod{\mathbb Z},
  \label{p5:eq:fixed-C-convention}
\end{equation}
whenever $C$ is nonsingular.  The coordinate change is
\[
 \overline D:G_{\rm row}\xrightarrow{\sim}G_{\rm col},
 \qquad [u]\longmapsto[Du],
\]
with inverse $[x]\mapsto[A^Tx]$.  Indeed,
$DC^T=CD^T$, $A^TC=C^TA$, $A^TD-C^TB=I$, and
$DA^T-CB^T=I$.  The symplectic relation $CD^T=DC^T$
implies
\begin{equation}
  (C^{-1}D)^T=D^TC^{-T}=C^{-1}D,
\end{equation}
so $Q_\phi$ is symmetric, and $CQ_\phi=D$ shows directly that it descends on
$G_{\rm row}$.

In the direct column model the same linking form is represented instead by
$AC^{-1}$.  Thus a formula written in row coordinates must be transported
by \(\overline D\) before it is used on \(\operatorname{coker}(C)\).
The matrices \(C^{-1}D\) and \(DC^{-1}\) cannot be interchanged in general.
Diagonal examples cannot detect the difference, which is why non-diagonal
examples are essential convention tests.

\subsection{Root, level, and color conventions}

The global coefficient dictionary is
\[
 Q=Q_{\mathrm{Habiro}}=Q_{\widehat Z}=A^4,
 \qquad q_{\mathrm{Cost}}=A^2.
\]
Here \(A\) is the Kauffman-bracket parameter and \(q_{\mathrm{Cost}}\)
is the quantum parameter in the convention of Costantino
\cite{Costantino}.
This is an equality of coordinate variables, not an identification of the
Habiro and disk completions.  We distinguish $Q$ from all root-of-unity
specializations.
For the $SU(2)$ category, set
\begin{equation}
  k\ge 2,
  \qquad \ell=k-2,
  \qquad \zeta_k=e^{2\pi i/k}.
\end{equation}
The integer color $j\in\{0,\ldots,\ell\}$ denotes spin $j/2$.  At generic
$Q$ we use the symmetric quantum integer
\begin{equation}
  [n]_Q=\frac{Q^{n/2}-Q^{-n/2}}{Q^{1/2}-Q^{-1/2}},
  \qquad [n]_Q!=\prod_{r=1}^n[r]_Q.
  \label{p5:eq:symmetric-Q-integer}
\end{equation}
At a root, branch choices involving $Q^{1/2}$ are fixed by
$\zeta_k^{1/2}=e^{\pi i/k}$.  A formula with category level $\ell$ must not
silently replace the root order $k=\ell+2$ by $\ell$.

We normalize the WRT invariant by
\begin{equation}
  \tau_k(S^3)=1.
\end{equation}
This does not normalize the disk block to one.  In the reduced convention
used below,
\begin{equation}
  \widehat Z_0(S^3;Q)
  =2\bigl(Q^{1/2}-Q^{-1/2}\bigr).
  \label{p5:eq:S3-disk-block}
\end{equation}
The Weyl-denominator factor in \eqref{p5:eq:S3-disk-block} is precisely what
relates the radial limit of a block to an $S^3$-normalized WRT invariant.

\subsection{The orientation fixed for the Poincar\'e sphere}

Write
\begin{equation}
  P=\partial(-E_8)=\Sigma(2,3,5).
\end{equation}
Our orientation dictionary is
\begin{equation}
  \boxed{
  P=S^3_{-1}(\overline{T}_{2,3})
   =-S^3_{+1}(T_{2,3}),
  }
  \label{p5:eq:poincare-orientation-dictionary}
\end{equation}
where $T_{2,3}$ is the right-handed trefoil and
$\overline{T}_{2,3}$ is its mirror.  Thus a $+1$ right-handed-trefoil
presentation targets $-P$, not $P$.  Orientation reversal complex
conjugates the finite WRT invariant and changes the disk block
nontrivially; it is not an overall monomial convention.

\subsection{Finite reconstruction and checking data}

\begin{definition}[Finite verification data]
\label{p5:def:certificate}
Finite verification data for a stated claim specify the combinatorial or
algebraic input, the conventions, and a calculation that a reader can check.
For a marked Heegaard diagram, the data give the signed cyclic intersection
orders and surface framings needed to reconstruct the diagram.  For an
exact matrix identity, they give the matrices and the identity to be checked.
A numerical check also records its tested parameters and precision; such
data support only the stated finite check.
\end{definition}

For the marked Poincar\'e diagram, the finite input consists of signed cyclic
intersection orders and the oriented surface convention.  Pairing successive
half-edges reconstructs the ribbon surface; its face cycles determine the
genus, and the signed crossings determine the intersection matrices
(\cref{p5:prop:P-ribbon-reconstruction,p5:cert:marked-P-diagram}).  The
recorded attaching relators give a separate fundamental-group check.
For the page-adapted construction, the monodromy, the eight ordered
slides, and the self-gluing map are the geometric input
(\cref{p5:eq:P-self-gluing-slides,p5:eq:P-page-self-gluing}); the extended RT
gluing axiom then computes the canonical scalar.  The separate five-chain
calculations test the displayed word, phase, and normalization at the stated
levels; their finite agreement does not supply the all-level gluing proof.

Numerical agreement at finitely many levels can detect a wrong word, phase,
or normalization, but it does not establish an all-level identity.
Conversely, an all-level topological proof still needs explicit convention
checks before it identifies a particular displayed matrix product.  The
statements below distinguish exact reconstruction, numerical evidence,
and unresolved identifications.

\subsection{Scope of the closed construction}

The trivalent basis, local $6j$ calculus, and homological data do not by
themselves define a generic boundary invariant.  The positive theorem in
this paper contracts both handlebody boundaries at each finite root and only
then performs Habiro descent on the integral-homology-sphere locus.  The
Poincar\'e case has extra manifold-specific joint data; the radial comparison
has the separate plumbing hypotheses stated in
\cref{p5:thm:headline-radial}.

%% file: P5/sections/02_poincare_blocks.tex

\section{The corrected Poincar\'e target}
\label{p5:ch:corrected-poincare-target}

The Poincar\'e sphere is the convention-sensitive test case: it exposes the
orientation, fractional-power, and exceptional-endpoint data that a general
closed-scalar theorem can hide.  This section defines the corrected block
before constructing the marked genus-two gluing.

\subsection{The false theta series and the oriented block}

Define the periodic function $\chi_{60}:\mathbb Z\to\{-1,0,1\}$ by
\begin{equation}
 \chi_{60}(m)=
 \begin{cases}
 +1,&m\equiv1,11,19,29\pmod{60},\\
 -1,&m\equiv31,41,49,59\pmod{60},\\
 0,&\text{otherwise}.
 \end{cases}
 \label{p5:eq:chi60}
\end{equation}
Set
\begin{equation}
 A(Q)=\sum_{m\ge1}\chi_{60}(m)
 Q^{(m^2-1)/120}.
 \label{p5:eq:A-periodic}
\end{equation}
This is a false theta series: the periodic coefficient is odd under
\(m\mapsto-m\), and the sum retains the positive integers rather than
summing symmetrically over \(\mathbb Z\).
Every nonzero residue in \eqref{p5:eq:chi60} has square congruent to one
modulo $120$, so $A(Q)\in\mathbb Z[[Q]]$.  Its beginning is
\begin{equation}
 A(Q)=1+Q+Q^3+Q^7-Q^8-Q^{14}-Q^{20}-Q^{29}+Q^{31}+\cdots.
 \label{p5:eq:A-first-terms}
\end{equation}
The residue calculation is correct, but $A(Q)$ alone is not the homological
block of $P$.

Let
\begin{equation}
 \chi_0(Q)=\sum_{n\ge0}\frac{Q^n}{(Q^{n+1};Q)_n},
 \qquad
 (a;Q)_n=\prod_{j=0}^{n-1}(1-aQ^j).
\end{equation}

The following theorem is an imported block calculation: in the fixed
orientation it is the Poincar\'e example and Brieskorn plumbing formula of
\cite[Section~3.4, equations~(26)--(28), and Proposition~4.8]{GukovManolescu},
with the radial normalization also agreeing with
\cite{LawrenceZagier}.  It is used as a named input and is not rederived
 here.

Gukov--Manolescu attribute the resurgence calculation of this block to
Gukov--Mari\~no--Putrov \cite[Section~3.4]{GukovMarinoPutrov2016}.
The negative-plumbing formula below uses the normalization printed by
Gukov--Manolescu, including its exceptional additive term.

\Needspace{4\baselineskip}
\begin{theorem}[oriented Poincar\'e blocks]
\label{p5:thm:correct-poincare-blocks}
In the orientation convention
$P=\partial(-E_8)=\Sigma(2,3,5)$ of
\eqref{p5:eq:poincare-orientation-dictionary},
\begin{align}
 \widehat Z_0(P;Q)
 &=Q^{-3/2}\bigl(2-A(Q)\bigr),
 \label{p5:eq:P-correct-block}\\
 \widehat Z_0(-P;Q)
 &=Q^{3/2}\bigl(2-\chi_0(Q)\bigr).
 \label{p5:eq:minusP-correct-block}
\end{align}
In particular, the two orientations are not related by changing only an
overall sign or monomial power.
\end{theorem}

The opposite-orientation formula is recorded in
\cite[Section~3.4, following Theorem~3.9]{GukovManolescu};
it is not obtained from the first formula by a
monomial change.

This example also belongs to the false-/mock-theta picture of orientation
reversal studied in \cite[Section~7]{ChengEtAlModularity2020}, where a
general relation is proposed and specific examples are analyzed.

\paragraph{The endpoint correction and its role.}
The displayed pair of formulas separates the orientation-sensitive output
from the residue calculation that helps describe it.  The series $A(Q)$
records the periodic contribution, but the next step must still account for
the exceptional lower endpoint in the oriented plumbing reduction.  The
endpoint proposition identifies that missing contribution and combines its
fractional power with the residue series; it is therefore a correction to the
block formula, not a renormalization of $A(Q)$ and not a new radial
normalization.

After removing the leading $Q^{-3/2}$ from \eqref{p5:eq:P-correct-block},
\begin{equation}
 Q^{3/2}\widehat Z_0(P;Q)
 =1-Q-Q^3-Q^7+Q^8+Q^{14}+Q^{20}+Q^{29}-Q^{31}-\cdots.
 \label{p5:eq:P-block-first-terms}
\end{equation}

\subsection{The exceptional endpoint}

For pairwise coprime $(b_1,b_2,b_3)$ put $p=b_1b_2b_3$ and
\begin{align}
 \alpha_1&=p-b_1b_2-b_1b_3-b_2b_3,\\
 \alpha_2&=p+b_1b_2-b_1b_3-b_2b_3,\\
 \alpha_3&=p-b_1b_2+b_1b_3-b_2b_3,\\
 \alpha_4&=p+b_1b_2+b_1b_3-b_2b_3.
\end{align}
For $(2,3,5)$ these are
\begin{equation}
  (\alpha_1,\alpha_2,\alpha_3,\alpha_4)=(-1,11,19,31).
  \label{p5:eq:poincare-alphas}
\end{equation}
The negative value $\alpha_1=-1$ changes a lower summation endpoint in the
Brieskorn reduction.  In the oriented Brieskorn formula of
\cite[Proposition~4.8, equation~(56)]{GukovManolescu}, this produces a term that is invisible after reducing
all indices modulo $60$.

\begin{proposition}[exceptional endpoint]
\label{p5:prop:poincare-endpoint}
For the $(2,3,5)$ negative-plumbing calculation,
\begin{equation}
 C_{235}=2Q^{1/120},
 \qquad
 \Delta_{235}=-\frac{181}{120},
 \qquad
 \Phi_{235}(Q)=Q^{1/120}A(Q).
\end{equation}
Consequently
\begin{equation}
 Q^{\Delta_{235}}\bigl(C_{235}-\Phi_{235}(Q)\bigr)
 =Q^{-3/2}\bigl(2-A(Q)\bigr).
 \label{p5:eq:endpoint-derivation}
\end{equation}
\end{proposition}

\begin{proof}
The endpoint at \((2,3,5)\) must be retained before the residue classes
are reduced.  The following calculation shows the additive contribution
that would otherwise be lost.

Specializing the endpoint term of
\cite[Proposition~4.8 and the end of its proof]{GukovManolescu}
at $(2,3,5)$ gives
$2Q^{1/120}$.  Factoring the
common $Q^{1/120}$ from the endpoint and false theta gives
\begin{equation}
 -\frac{181}{120}+\frac1{120}=-\frac32,
\end{equation}
which proves \eqref{p5:eq:endpoint-derivation}.
\end{proof}

This endpoint is a diagnostic for every proposed direct recoupling
derivation.  A calculation that retains only the eight nonzero residue
classes modulo $60$ can reproduce $A(Q)$ while still missing the block.

\subsection{Finite normalization and radial limits}

Let $\tau_k$ be normalized by $\tau_k(S^3)=1$, and use the radial branch
$\zeta_k^{1/2}=e^{\pi i/k}$.  The Lawrence--Zagier radial theorem
\cite{LawrenceZagier} in the
present convention is
\begin{equation}
 \boxed{
 \lim_{Q\to\zeta_k}^{\mathrm{rad}}
 \widehat Z_0(P;Q)
 =2\bigl(\zeta_k^{1/2}-\zeta_k^{-1/2}\bigr)\tau_k(P).
 }
 \label{p5:eq:P-radial-limit}
\end{equation}
Equivalently, using \eqref{p5:eq:S3-disk-block},
\begin{equation}
 \lim_{Q\to\zeta_k}^{\mathrm{rad}}
 \frac{\widehat Z_0(P;Q)}{\widehat Z_0(S^3;Q)}
 =\tau_k(P).
 \label{p5:eq:block-ratio-radial}
\end{equation}
Thus an $S^3$-normalized vacuum amplitude is compared with a ratio of
blocks, not directly with $A(Q)$ or with a block normalized to have constant
term one.

\subsection{Why radial data do not select a disk series}

The infinite Euler product
\begin{equation}
  (Q;Q)_\infty=\prod_{n\ge1}(1-Q^n)
\end{equation}
is holomorphic for $|Q|<1$ and has radial value zero at every root of unity.
Hence adding a polynomial multiple of $(Q;Q)_\infty$ preserves all radial
values.  Root data alone therefore do not distinguish arbitrary disk
functions.

\begin{remark}[the rank-one shortcut is circular]
\label{p5:rem:rank-one-circularity}
Declaring the allowed functions to be the span of a proposed answer and
then assuming that the unknown Heegaard extraction belongs to that span
does not prove the membership assumption.  A single abelian block label is
a label-counting statement; it does not make the analytic target space
one-dimensional.
\end{remark}

The missing structure can be a generic-$Q$ construction, a growth theorem,
or a distinguished lift compatible with the cyclotomic and disk data.  For
$P$, the last option is available explicitly.

\subsection{The Poincar\'e Habiro bridge}

Following Habiro's unified Poincar\'e formula \cite{Habiro}, define
\begin{equation}
 J_P(Q)=\frac1{1-Q}
 \sum_{m\ge1}Q^{m-1}(Q^m;Q)_m.
 \label{p5:eq:P-Habiro-invariant}
\end{equation}
At a root of unity different from one, the sum truncates and evaluates the
unified WRT invariant \cite{Habiro}.  The Poincar\'e strange identity
\cite{Hikami2005,Habiro} gives the
coefficientwise disk series
\begin{equation}
 A(Q)=\sum_{n\ge0}Q^n(Q^n;Q)_n.
 \label{p5:eq:P-strange-series}
\end{equation}
Separating the $n=0$ term yields the exact bridge
\begin{equation}
 A(Q)=1+Q(1-Q)J_P(Q),
 \label{p5:eq:A-Habiro-bridge}
\end{equation}
where the right side is understood through the distinguished lift compatible
with the cyclotomic and disk data,
not as an assertion that every Habiro element has a disk expansion.
Substitution into the oriented block formula of
\cite[Section~3.4, equation~(26)]{GukovManolescu} gives
\begin{equation}
 \widehat Z_0(P;Q)
 =Q^{-3/2}\bigl(1-Q(1-Q)J_P(Q)\bigr).
 \label{p5:eq:P-block-Habiro-form}
\end{equation}

The two realizations carry different information.  The
cyclotomic component is determined by root evaluations; the coefficientwise
$\mathbb Z[[Q]]$ component is additional data.  Section
\ref{p5:ch:poincare-certificate} constructs the joint element used in
\eqref{p5:eq:A-Habiro-bridge}.

\subsection{From the block formula to the marked gluing}

The block computation provides the following data:
\begin{enumerate}
 \item the residue function \eqref{p5:eq:chi60} and integrality of its
 exponents;
 \item the oriented blocks \eqref{p5:eq:P-correct-block} and
 \eqref{p5:eq:minusP-correct-block};
 \item the endpoint formula \eqref{p5:eq:endpoint-derivation};
 \item the radial normalization \eqref{p5:eq:P-radial-limit};
 \item the Poincar\'e-specific joint identity
 \eqref{p5:eq:A-Habiro-bridge}.
\end{enumerate}
What remains at this stage is to derive the finite invariant from a fully
marked and normalized genus-two operator, and then to show that the
distinguished compatible lift is the one attached to that finite invariant.
The
next section supplies both statements for $P$ without claiming a universal
block-extraction theorem.

%% file: P5/sections/03_poincare_certificate.tex

\section{Genus-two gluing and a joint lift for the Poincar\'e sphere}
\label{p5:ch:poincare-certificate}

The page-adapted genus-two self-gluing identifies the closed manifold before
the finite TQFT gluing axiom computes its invariant.  The signed ribbon
diagram independently identifies the same oriented manifold.  The
five-chain/theta coordinates then test the finite scalar and phase; their
role remains distinct from the all-level gluing proof.

\subsection{From the gluing to the joint lift}

The page-adapted gluing gives the Poincar\'e-specific chain:
\begin{equation}
\begin{aligned}
 \text{page-adapted genus-two self-gluing}
 &\longrightarrow \text{canonical extended RT scalar}\\
 &\longrightarrow \text{distinguished joint Habiro/disk lift}.
\end{aligned}
 \label{p5:eq:P-certificate-chain}
\end{equation}
Every arrow has a geometric or algebraic proof.  The signed ribbon diagram in
the next subsection independently gives a genus-two diagram for the same
oriented manifold.  The Arthamonov--Shakirov five-chain/theta coordinates
later in the section provide independent finite checks.  No explicit
marking change from either the ribbon code or the page-adapted self-gluing cap
to that theta cap is asserted.  Symbolic calculations supply discriminating
falsification tests; they are not used to replace the all-level TQFT argument.

\subsection{The marked ribbon diagram}

Take ordered, oriented lower curves $\ell_1,\ell_2$ and upper curves
$u_1,u_2$.  The cyclic presentation is the Poincar\'e Heegaard code recorded
by Kashaev--Virelizier \cite{KashaevVirelizier}; its based intersection
orders are
\begin{align}
 \ell_1&=(1,2,3,4,5,6,7),
 &\ell_2&=(a,b,c,d,e),\label{p5:eq:P-lower-orders}\\
 u_1&=(1,2,3,4,a,6,c),
 &u_2&=(b,7,d,e,5).\label{p5:eq:P-upper-orders}
\end{align}
The positive intersections are
\begin{equation}
 \{1,2,3,4,d,e\},
\end{equation}
and the negative intersections are
\begin{equation}
 \{5,6,7,a,b,c\}.
\end{equation}
Together with the oriented surface convention, these lists determine the
local ribbon rotation at every crossing.  Pairing successive half-edges
along each oriented curve gives a finite combinatorial map.

\begin{proposition}[ribbon reconstruction]
\label{p5:prop:P-ribbon-reconstruction}
The signed code \eqref{p5:eq:P-lower-orders}--\eqref{p5:eq:P-upper-orders}
reconstructs a connected oriented surface with
\begin{equation}
 V=12,\qquad E=24,\qquad F=10,\qquad \chi=-2,\qquad g=2.
\end{equation}
Its face lengths are six $4$-cycles and four $6$-cycles.  With upper curves
as rows and lower curves as columns, its geometric and algebraic
intersection matrices are
\begin{equation}
 G=\begin{pmatrix}5&2\\2&3\end{pmatrix},
 \qquad
 I=\begin{pmatrix}3&-2\\-2&1\end{pmatrix}.
 \label{p5:eq:P-intersection-matrices}
\end{equation}
Moreover,
\begin{equation}
 \det I=-1,
 \qquad \operatorname{SNF}(I)=I_2.
\end{equation}
Here \(\operatorname{SNF}\) denotes Smith normal form, with positive
diagonal entries.
\end{proposition}

\begin{proof}
The cyclic code determines the surface through its face cycles and the
intersection matrices through its crossings.

The vertex rotation and edge involution are read directly from the signed
cyclic lists.  Their product has the stated ten face cycles, giving
$12-24+10=-2$.  Summing absolute and signed crossings for each upper/lower
pair gives $G$ and $I$.  The determinant and Smith form are immediate exact
integer calculations.
\end{proof}

The independent planar description of Guadagnini--Mathieu--Thuillier
\cite{GMT} reads the attaching relators
\begin{equation}
 r_1=x^{-4}yxy,
 \qquad
 r_2=y^{-2}xyx.
 \label{p5:eq:P-planar-relators}
\end{equation}
Their exponent matrix is
\begin{equation}
 E=\begin{pmatrix}-3&2\\2&-1\end{pmatrix}=-I,
 \label{p5:eq:P-relator-intersection-check}
\end{equation}
which independently checks all four signed intersections.  If
\begin{equation}
 s_1=(xy)^2x^{-5},
 \qquad s_2=(xy)^2y^{-3},
\end{equation}
then free reduction gives
\begin{equation}
 r_1=x^{-5}s_1x^5,
 \qquad r_2=y^{-2}s_2y^2.
\end{equation}
Thus the normal closure gives the binary-triangle presentation
\begin{equation}
 \langle x,y\mid x^5=y^3=(xy)^2\rangle.
 \label{p5:eq:binary-icosahedral-presentation}
\end{equation}
For example, over $\mathbb F_5$ the matrices
\begin{equation}
 X=\begin{pmatrix}0&1\\4&3\end{pmatrix},
 \qquad
 Y=\begin{pmatrix}0&4\\1&1\end{pmatrix}
\end{equation}
satisfy
\begin{equation}
 X^5=Y^3=(XY)^2=-I,
\end{equation}
and generate all $120$ elements of $SL(2,\mathbb F_5)$.  This is an exact
finite witness for the nontrivial binary-icosahedral quotient, while the
primary marked-diagram identification supplies the topological
identification.

\Needspace{4\baselineskip}
\begin{certificate}[A marked Poincar\'e diagram]
\label{p5:cert:marked-P-diagram}
The signed code \eqref{p5:eq:P-lower-orders}--\eqref{p5:eq:P-upper-orders}, with
its surface framings, is a marked genus-two Heegaard diagram for the
Poincar\'e homology sphere.  Its first homology is trivial and its
fundamental group is binary icosahedral.
\end{certificate}

\begin{proof}
Proposition~\ref{p5:prop:P-ribbon-reconstruction} proves that the code is a
genus-two diagram and that its attaching matrix is unimodular.
Equations~\eqref{p5:eq:P-planar-relators}--\eqref{p5:eq:binary-icosahedral-presentation}
identify its fundamental group.  The independent diagram descriptions in
\cite{KashaevVirelizier,GMT} identify it as Poincar\'e's.  The orientation used
below is fixed separately by the positive open-book monodromy and its
negative-trefoil surgery dual, not by the unoriented group presentation.
\end{proof}

\subsection{The page-adapted self-gluing and a five-chain coordinate candidate}

Let $S_{1,1}$ be a once-punctured torus with dual curves $a,b$.  The
Poincar\'e open book and its surgery orientation are those of
\cite{BakerHoffman}; in the chosen orientation its monodromy is
\begin{equation}
 h=(T_aT_b)^5.
 \label{p5:eq:P-page-monodromy}
\end{equation}
Here \(T_a,T_b\) are positive Dehn twists.  Doubling the page gives a genus-two Heegaard surface and an adapted gluing
representative \cite{Plamenevskaya}.  We use the self-gluing handlebody
$H_{\mathrm{sg}}$ of Lipshitz--Ozsv\'ath--Thurston
\cite[Section~9.5, Definition~9.12 and Figures~44--45]{LOT}.  In their
genus-two split pointed-matched-circle marking it is obtained from the split
handlebody by the eight ordered slides
\begin{equation}
\begin{gathered}
 5\text{ over }4,\quad 2\text{ over }1,\quad 3\text{ over }2,\quad
 4\text{ over }3,\\
 2\text{ over }1,\quad 6\text{ over }5,\quad 7\text{ over }6,\quad
 2\text{ over }3.
\end{gathered}
\label{p5:eq:P-self-gluing-slides}
\end{equation}
Denote the two page arc slides called $A,B$ in that source by
$\mathsf A_{\mathrm{pg}},\mathsf B_{\mathrm{pg}}$ here, to avoid collision
with the bracket coordinate and the five-chain generators.
Write \(Y_\Psi\) for the mapping cylinder of a page-induced gluing map
\(\Psi\).

\begin{certificate}[The page-adapted Poincar\'e self-gluing]
\label{p5:cert:P-page-self-gluing}
With the positive-open-book orientation,
\begin{equation}
 P=-H_{\mathrm{sg}}\cup
 Y_{\Psi_P}\cup H_{\mathrm{sg}},
 \qquad
 \Psi_P=(\mathsf A_{\mathrm{pg}}\mathsf B_{\mathrm{pg}})^5.
 \label{p5:eq:P-page-self-gluing}
\end{equation}
\end{certificate}

\begin{proof}
The doubled-page construction gives the genus-two Heegaard surface
\cite{Plamenevskaya}.  Lipshitz--Ozsv\'ath--Thurston define
$H_{\mathrm{sg}}$, give the eight slides in
\eqref{p5:eq:P-self-gluing-slides}, extend the two page twists to the
genus-two mapping cylinders, and identify the capped cylinder
$-H_{\mathrm{sg}}\cup Y_{(AB)^5}\cup H_{\mathrm{sg}}$ with the Poincar\'e
sphere \cite[Section~9.5]{LOT}.  The positive monodromy and negative-trefoil surgery dual
fix the orientation $P=\partial(-E_8)$ \cite{BakerHoffman}.
\end{proof}

There is also a useful five-chain coordinate candidate.  In the
Arthamonov--Shakirov marking \cite{ArthamonovShakirov}, choose
\begin{equation}
 a=B_1,
 \qquad b=T_{A_2}(B_2),
 \qquad T_b=A_2B_2A_2^{-1}.
 \label{p5:eq:P-page-curves-AS}
\end{equation}
These are dual curves on the fixed closed surface.  Their conjugation can be
checked in the hyperelliptic braid model.  Put
\begin{equation}
 G_0=A_2^{-1}B_1^{-1}A_1^{-1}B_2,
 \qquad
 g=G_0^{-1}=B_2^{-1}A_1B_1A_2.
\end{equation}
Under the map from the six-strand braid group $B_6$ to the genus-two five-chain,
$g=\sigma_4^{-1}\sigma_1\sigma_2\sigma_3$, and the braid relations give
\begin{equation}
 g\sigma_1g^{-1}=\sigma_2,
 \qquad
 g\sigma_2g^{-1}=\sigma_3\sigma_4\sigma_3^{-1}.
\end{equation}
The faithful Artin action on the free group $F_6$ verifies these as identities of curves.
Thus the corresponding exact five-chain representative of the page mapping
class is
\begin{equation}
 \boxed{
 M_P^{\mathrm{five}}=G_0^{-1}(A_1B_1)^5G_0
     =(B_1A_2B_2A_2^{-1})^5.
 }
 \label{p5:eq:P-AS-word}
\end{equation}
Products are read with the rightmost factor acting first.
The positive $(3,5)$ braid lift is surgery-dual to the negative trefoil in
the orientation convention of \cite{BakerHoffman}.  This fixes the intended
orientation of the coordinate candidate; it does not identify its theta cap
with $H_{\mathrm{sg}}$.

As a necessary homological check, in the five-chain marking
\begin{equation}
 (M_P^{\mathrm{five}})_*=\begin{pmatrix}
 0&1&1&1\\
 -1&2&1&1\\
 -1&0&1&0\\
 1&-1&-1&0
 \end{pmatrix},
 \qquad
 C=\begin{pmatrix}-1&0\\1&-1\end{pmatrix}.
 \label{p5:eq:P-word-homology}
\end{equation}
Thus $\det C=1$.  The open book and curve identities, not this determinant,
identify the mapping class.  The determinant does not supply the missing
change of handlebody marking.

\begin{scopefirewall}[No page-cap-to-theta identification]
\label{p5:firewall:P-page-theta-dictionary}
The source for \cref{p5:cert:P-page-self-gluing} supplies the adapted
self-gluing handlebody and its eight slides from the split handlebody, but it
does not translate those slides and the two page cylinders into the fixed
Arthamonov--Shakirov theta marking.  Consequently we do not claim that
\begin{equation}
 \frac{\langle0|\rho_k^{\mathrm{five}}(M_P^{\mathrm{five}})|0\rangle}
      {\langle0|\rho_k^{\mathrm{five}}(I)|0\rangle}
 =\tau_k(P)
 \label{p5:eq:P-unclaimed-theta-ratio}
\end{equation}
holds for every $k$, where $\rho_k^{\mathrm{five}}$ denotes the five-chain
extended operator defined below.  The theta-vacuum ratio, the five-chain
Maslov lift, and
the printed matrices below are finite coordinate validation only.  The
all-level theorem uses \eqref{p5:eq:P-page-self-gluing} and its canonical
handlebody vectors instead.
\end{scopefirewall}

\subsection{The printed quantum-6j coordinate candidate}

The theta basis is indexed by admissible colorings of the graph with two
vertices joined by three edges.  In this subsection, the superscript
\(\mathrm{AS}\) refers to the Arthamonov--Shakirov coordinates.
Fix $k\ge2$, put $\ell=k-2$ and $Q=e^{2\pi i/k}$, and define
\begin{equation}
 S_{00}=\sqrt{\frac2k}\sin\frac{\pi}{k},
 \qquad
 \xi_k=\exp\!\left(\frac{3\pi i(k-2)}{4k}\right),
 \qquad
 d_j=\frac{\sin((j+1)\pi/k)}{\sin(\pi/k)}.
 \label{p5:eq:P-operator-scalars}
\end{equation}
An admissible triple has \(0\le j_i\le\ell\), satisfies the triangle
inequalities, and has even sum at most \(2\ell\)
\cite[arXiv v3, Section~1, equation~(6)]{ArthamonovShakirov}.
On the admissible theta basis, let
\begin{equation}
 G_{(j_1,j_2,j_3)}=\frac1{d_{j_1}d_{j_2}d_{j_3}}
 \label{p5:eq:theta-basis-metric}
\end{equation}
be the diagonal basis metric.  Let $B_n^{\mathrm{AS}}$ be the printed finite
genus-two matrix built from squared, level-truncated quantum $6j$ symbols,
with the $B_1,B_2$ entries given by the formulas in
\cite{ArthamonovShakirov}.  Define
\begin{equation}
 B_n^U=S_{00}B_n^{\mathrm{AS}},
 \qquad
 B_n^{\mathrm{coh}}=\xi_kB_n^U.
 \label{p5:eq:normalized-B-operators}
\end{equation}
The $A$ twists act by
\begin{equation}
 A_n|j_1,j_2,j_3\rangle
 =Q^{j_n(j_n+2)/4}|j_1,j_2,j_3\rangle.
 \label{p5:eq:normalized-A-operators}
\end{equation}

The scale and phase in \eqref{p5:eq:normalized-B-operators} are the
candidate coordinate normalization used by the finite validation suite.

\Needspace{4\baselineskip}
\begin{computation}[Finite AS-coordinate validation]
\label{p5:comp:P-finite-AS-coordinate-validation}
At the root orders $3\leq k\leq10$, direct evaluation at $50$-digit
working precision verifies, with residual below $10^{-30}$,
\begin{equation}
 (B_n^U)^\dagger G B_n^U=G,
 \qquad
 AB^UA=\xi_k B^UAB^U,
 \label{p5:eq:P-finite-AS-coordinate-checks}
\end{equation}
the commuting-generator relations, the $S^3$ denominator, and the
Poincar\'e vacuum ratio.  The $k=2$ theta space is one-dimensional and is
checked separately.  The independent negative-$E_8$ contraction checks
the target at $2\leq k\leq12$.
\end{computation}

These finite checks were reproduced from the recovered Wolfram Language
engines for this candidate.  The accompanying numerical reproducibility
supplement contains the executable formulas, commands, and residual tables,
including the separate one-dimensional case and a control omitting
\(\xi_k^8\).  In the original theta coordinates the metric identity above
is tested directly.  Matrix products are also evaluated after conjugation
by \(G^{1/2}\), where \(G^{1/2}B_n^UG^{-1/2}\) is unitary in the ordinary
metric.  Since the vacuum metric entry is one, this diagonal basis change
does not alter the vacuum ratio.  The negative-\(E_8\)/Habiro comparison
and the Maslov prefix table are checked with exact cyclotomic and rational
arithmetic, respectively; they are distinct from the 50-digit matrix tests.

\begin{scopefirewall}[Limits of the AS-coordinate validation]
\label{p5:firewall:P-AS-root-dictionary}
The natural formal comparison would identify
\[
 S_{00}G^{1/2}B_n^{\mathrm{AS}}G^{-1/2}
 \quad\text{with a root-of-unity recoupling--twist--recoupling operator.}
\]
Generic-$Q$ quantum-$6j$ orthogonality \cite{Costantino} does not by itself
supply the exact Arthamonov--Shakirov-to-semisimplified-root dictionary,
including truncation, the theta metric, the $S_{00}$ closure scalar, and
the projective phase.  We therefore do not claim an all-$k$ identification
of the printed AS matrices with the canonical RT operator.  No theorem below
concerning Habiro descent, the compatible Habiro/disk lift, or closure uses
such an identification; all of them use the canonical page-adapted extended
RT gluing scalar directly.
\end{scopefirewall}

\subsection{The Maslov lift of the five-chain coordinate candidate}

We spell out the exact integer calculation that fixes the nonlocal phase of
the five-chain coordinate candidate, using Hansen's extended-TQFT Maslov
convention \cite{Hansen}.  In the
ordered homology basis $(p_1,p_2,q_1,q_2)$ put
\[
 J=\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix},
 \qquad
 L=\operatorname{span}(p_1,p_2),
 \qquad
 \omega_{\mathrm{Tur}}=-J.
\]
If $X_1,X_2,X_3$ are column bases of three Lagrangians, let
$K=\ker[X_1\ X_2\ {-X_3}]$.  Write
$z=(a,b,c)\in K$, $x_2=X_2b$, and $x_3=X_3c$.  The Kashiwara--Wall form is
\begin{equation}
 q_K(z,z')=\frac12\bigl(
 x_2^{\mathsf T}\omega_{\mathrm{Tur}}x'_3
 +(x'_2)^{\mathsf T}\omega_{\mathrm{Tur}}x_3\bigr),
 \qquad
 \mu(X_1,X_2,X_3)=\operatorname{sign}(q_K).
 \label{p5:eq:P-Maslov-coordinate-form}
\end{equation}
Thus every entry below is computed as the signature of the rational symmetric
form defined by \eqref{p5:eq:P-Maslov-coordinate-form}, not by a
floating-point or finite-level test.  One nonzero form is displayed after the
table.

For a curve vector $v$, the positive twist acts by
$T_v=I_4-vv^{\mathsf T}J$.  The marked curves are
\[
\begin{array}{c|ccccc}
 &A_1&B_1&A_2&B_2&A_3\\ \hline
v&(1,0,0,0)&(0,0,1,0)&(1,1,0,0)&(0,0,0,1)&(0,1,0,0).
\end{array}
\]
For a left-to-right word $h_1\cdots h_m$, put
$g_{r-1}=h_1\cdots h_{r-1}$ and accumulate
\begin{equation}
 \mu_r=\mu(h_rL,L,g_{r-1}^{-1}L).
 \label{p5:eq:P-Maslov-prefix-rule}
\end{equation}
Applying \eqref{p5:eq:P-Maslov-coordinate-form} to these integer matrices
gives the complete prefix table
\begin{equation}
\begin{array}{c|c|c|c}
\text{word segment}&\text{successive Turaev cocycles}&
 \text{segment sum}&\text{cumulative sum}\\ \hline
I=A_1B_1A_2B_2A_3&0,0,0,0,0&0&0\\
(B_1A_2B_2A_2^{-1})_1&0,0,0,0&0&0\\
(B_1A_2B_2A_2^{-1})_2&1,0,1,0&2&2\\
(B_1A_2B_2A_2^{-1})_3&1,0,1,0&2&4\\
(B_1A_2B_2A_2^{-1})_4&1,0,1,0&2&6\\
(B_1A_2B_2A_2^{-1})_5&1,0,1,0&2&8
\end{array}
\label{p5:eq:P-Maslov-prefix-table}
\end{equation}
For example, the first nonzero entry is the initial $B_1$ in the second
four-letter block.  Its prefix is
\[
 g=B_1A_2B_2A_2^{-1}
 =\begin{pmatrix}
 1&-1&-1&-1\\0&0&-1&-1\\1&-1&0&-1\\0&1&1&2
 \end{pmatrix}.
\]
For the three Lagrangians in
\eqref{p5:eq:P-Maslov-prefix-rule}, a nullspace basis of
$[X_1\ X_2\ {-X_3}]$ is
\[
 (0,-1,0,1,0,0),
 \qquad
 (-1,1,2,0,1,1).
\]
In that basis \eqref{p5:eq:P-Maslov-coordinate-form} is
$\operatorname{diag}(0,2)$, so its signature is $+1$, as printed in the
table.  The remaining entries use the same integer calculation.

The same calculation gives weights $0$ and $1$ for $ABA$ and $BAB$,
respectively, while their integral homology matrices agree.  This
is the exact braid-prefix sign calibration for the orientation convention
$\omega_{\mathrm{Tur}}=-J$.

The Turaev composition law \cite{Hansen} has multiplier
$\xi_k^{\mu}$.  Summing the complete table gives
\begin{equation}
 \mu_{\mathrm{Tur}}(I)=0,
 \qquad
 \mu_{\mathrm{Tur}}(M_P^{\mathrm{five}})=8,
 \qquad
 I=A_1B_1A_2B_2A_3.
 \label{p5:eq:P-Maslov-totals}
\end{equation}
The genus-two five-chain construction in \cite{ArthamonovShakirov}
identifies
$I=A_1B_1A_2B_2A_3$ as the inversion that glues the two genus-two
handlebodies to $S^3$; this is the geometric denominator for the separate
theta-coordinate ratio.
If $P_{\mathrm{RT}}^{\mathrm{proj}}(w)$ denotes the literal product of the
canonical projective RT generators in Hansen's convention, the five-chain
extended operators are
\begin{equation}
 \rho_k^{\mathrm{five}}(M_P^{\mathrm{five}})
   =\xi_k^8P_{\mathrm{RT}}^{\mathrm{proj}}(M_P^{\mathrm{five}}),
 \qquad
 \rho_k^{\mathrm{five}}(I)=P_{\mathrm{RT}}^{\mathrm{proj}}(I).
 \label{p5:eq:P-extended-operators}
\end{equation}

\begin{theorem}[page-adapted finite Poincar\'e equality]
\label{p5:thm:P-finite-WRT}
For every $k\ge2$, let $v_{\mathrm{sg},k}^{+}$ and
$v_{\mathrm{sg},k}^{-}$ be the canonical state and dual cap functional
(called a \emph{cotest}) assigned to
$H_{\mathrm{sg}}$ and $-H_{\mathrm{sg}}$, and let
$\rho_{\mathrm{sg},k}^{\mathrm{RT}}(\widetilde\Psi_P)$ be the canonical
extended RT operator assigned to the page-adapted mapping cylinder in
\eqref{p5:eq:P-page-self-gluing}; the tilde denotes the extended lift induced
by that capped cobordism.  Then the normalized gluing scalar satisfies
\begin{equation}
 \boxed{
 \frac{\bigl\langle v_{\mathrm{sg},k}^{-},
      \rho_{\mathrm{sg},k}^{\mathrm{RT}}(\widetilde\Psi_P)
      v_{\mathrm{sg},k}^{+}\bigr\rangle_{\mathrm{ext}}}
      {Z_k^{\mathrm{RT}}(S^3)}
 =\tau_k(P).
 }
 \label{p5:eq:P-finite-WRT-ratio}
\end{equation}
\end{theorem}

\begin{proof}
Proposition~\ref{p5:cert:P-page-self-gluing} identifies the capped
page-adapted mapping cylinder with the oriented manifold $P$.  The finite TQFT
gluing axiom \cite[\S1.A]{BHMV95} and Hansen's extended composition law
\cite{Hansen} therefore identify the numerator with the extended RT partition
function of that closed manifold.  Division by the nonzero $S^3$ scalar gives
the convention normalized by $\tau_k(S^3)=1$.  The argument applies at every
$k\ge2$ and uses neither a theta-vacuum cap nor the five-chain coordinate
candidate.
\end{proof}

The independent finite target is the terminating Habiro expression
\cite{Habiro}
\begin{equation}
 \tau_k(P)=\frac1{1-Q}
 \sum_{m=1}^{k-1}Q^{m-1}(Q^m;Q)_m,
 \qquad Q=e^{2\pi i/k}.
 \label{p5:eq:P-finite-Habiro-target}
\end{equation}
Direct quantum-$6j$ evaluations at several discriminating levels agree with
\eqref{p5:eq:P-finite-Habiro-target} and with an independent negative-$E_8$
contraction.  Omitting the relative $\xi_k^8$ fails these tests.  These
checks detect errors in the candidate word, theta coordinate, orientation, or
phase.  The proof for every $k$ is instead
Theorem~\ref{p5:thm:P-finite-WRT} in the page-adapted marking.

The finite closed invariant comes from the page-adapted capped cobordism:
\(H_{\mathrm{sg}}\) and \(\Psi_P\) specify the geometric self-gluing that
produces \(P\).  The five-chain word \(M_P^{\mathrm{five}}\), together with
the phase and framing checks involving \(\xi_k\) and
\(\mu_{\mathrm{Tur}}\), supplies independent finite-level validation
coordinates.  The compatible lift below is built from the finite invariant
\(\tau_k(P)\); it does not identify the two choices of cap data or turn the
five-chain validation route into the geometric proof.

\subsection{The distinguished compatible lift}

Let
\begin{equation}
 (Q)_n=\prod_{j=1}^n(1-Q^j),
 \qquad
 \widehat{\mathbb Z[Q]}
 =\varprojlim_n\mathbb Z[Q]/((Q)_n)
\end{equation}
be the Habiro completion.  Evaluation at all roots of unity is injective, so
Theorem~\ref{p5:thm:P-finite-WRT} determines the Habiro component $J_P$.
It does not yet determine a disk component.

For $P$ there is a distinguished larger completion
\begin{equation}
 \mathcal R
 =\varprojlim_n\mathbb Z[Q]/\bigl(Q^n(Q)_n\bigr)
 \cong\widehat{\mathbb Z[Q]}\times\mathbb Z[[Q]].
 \label{p5:eq:P-joint-completion}
\end{equation}
Indeed, $(Q)_n=\prod_{j=1}^n(1-Q^j)\equiv1\pmod Q$, so its image is a
unit modulo $Q^n$.  Thus the ideals $(Q^n)$ and $((Q)_n)$ are comaximal,
and the finite Chinese remainder theorem gives compatible isomorphisms
\begin{equation}
 \mathbb Z[Q]/\bigl(Q^n(Q)_n\bigr)
 \cong
 \mathbb Z[Q]/((Q)_n)\times\mathbb Z[Q]/(Q^n).
 \label{p5:eq:P-joint-finite-CRT}
\end{equation}
Passing to inverse limits gives the first factor as the Habiro completion
and the second as $\mathbb Z[[Q]]$.  Equivalently, in the two-parameter
product system the diagonal is cofinal, since $n\ge\max\{a,b\}$ dominates
the pair of levels $(a,b)$; this proves the displayed isomorphism.
The product decomposition leaves the disk coordinate free: the Habiro
coordinate alone does not select it.  The series below supplies the
additional Poincar\'e-specific datum.
Let $\pi_H$ and $\pi_0$ be the two projections.  Define
\begin{equation}
 h_m(Q)=Q^{m-1}\frac{(Q^m;Q)_m}{1-Q},
 \qquad
 \widetilde J_P=\sum_{m\ge1}h_m(Q).
 \label{p5:eq:P-joint-J}
\end{equation}
Here is the divisibility needed for convergence.  With
$\Phi _1(Q)=Q-1$, cyclotomic factorization gives
\begin{equation}
 (Q)_n=(-1)^n\prod_{d=1}^{n}\Phi_d(Q)^{\lfloor n/d\rfloor},
 \qquad
 (Q^m;Q)_m=\prod_{r=m}^{2m-1}(1-Q^r).
 \label{p5:eq:P-joint-cyclotomic-factorization}
\end{equation}
For every $d\ge2$, the interval $[m,2m-1]$ of $m$ consecutive integers
contains at least $\lfloor m/d\rfloor$ multiples of $d$.  Hence, when
$m\ge n+1$, the exponent of $\Phi_d$ in $(Q^m;Q)_m$ is at least
$\lfloor m/d\rfloor\ge\lfloor n/d\rfloor$.  There are $m$ factors
$1-Q^r$ in that product, so division by $1-Q$ leaves $\Phi_1$ with
exponent $m-1\ge n$.  Finally, the prefactor $Q^{m-1}$ is divisible by
$Q^n$.  Therefore
\begin{equation}
 h_m(Q)\in Q^n(Q)_n\qquad(m\ge n+1),
 \label{p5:eq:P-joint-tail-divisibility}
\end{equation}
and the sum converges in $\mathcal R$.
Now set
\begin{align}
 \widetilde B_P
 &=1+Q(1-Q)\widetilde J_P\notag\\
 &=\sum_{m\ge0}Q^m(Q^m;Q)_m.
 \label{p5:eq:P-joint-B}
\end{align}
The Poincar\'e strange identity \cite{Hikami2005,Habiro} gives
\begin{equation}
 \pi_H(\widetilde J_P)=J_P,
 \qquad
 \pi_0(\widetilde B_P)=A(Q).
 \label{p5:eq:P-joint-projections}
\end{equation}

\begin{theorem}[Poincar\'e joint compression]
\label{p5:thm:P-joint-compression}
The affine compression of the distinguished lift
\begin{align}
 \mathcal C_P(\widetilde J_P)
 &=Q^{-3/2}\left(1+Q(Q-1)\pi_0(\widetilde J_P)\right)\notag\\
 &=Q^{-3/2}\left(2-\pi_0(\widetilde B_P)\right)
 \end{align}
equals
\begin{equation}
 \boxed{
 \mathcal C_P(\widetilde J_P)
 =Q^{-3/2}\bigl(2-A(Q)\bigr)
 =\widehat Z_0(P;Q).
 }
 \label{p5:eq:P-joint-compression-result}
\end{equation}
\end{theorem}

\begin{proof}
We identify the two projections separately, using the root values for
the Habiro coordinate and the specified series for the disk coordinate.

The divisibility above makes \eqref{p5:eq:P-joint-J} and
\eqref{p5:eq:P-joint-B} well-defined in $\mathcal R$.
Theorem~\ref{p5:thm:P-finite-WRT} supplies their WRT root values, and
Habiro's all-root injectivity identifies the Habiro projection with $J_P$.
Apply the disk projection in \eqref{p5:eq:P-joint-projections}, use the
sourced oriented block of Theorem~\ref{p5:thm:correct-poincare-blocks}, and
retain the exceptional endpoint of
Proposition~\ref{p5:prop:poincare-endpoint}.  These inputs give the displayed
compression.
\end{proof}

\subsection{The closed Poincar\'e theorem and its scope}

The closing statement assembles three routes that have deliberately been
proved separately.  Page-adapted self-gluing supplies the all-level finite
invariant, the five-chain coordinates provide a delimited finite validation,
and the compatible Habiro/disk lift supplies the q-series compression.  The
three routes concern the same closed manifold but are not interchangeable:
the finite tables do not replace the all-level gluing argument.

\Needspace{4\baselineskip}
\begin{theorem}[Closed Poincar\'e realization]
\label{p5:thm:closed-P-certificate}
The page-adapted self-gluing in \eqref{p5:eq:P-page-self-gluing} gives
$\tau_k(P)$ through the canonical extended RT functor for every root order
$k\ge2$.  Separately, the five-chain coordinate candidate
$M_P^{\mathrm{five}}=(B_1A_2B_2A_2^{-1})^5$ has exact relative Maslov weight
$8$, and the normalized quantum-$6j$ matrices supply the finite validation of
\cref{p5:comp:P-finite-AS-coordinate-validation}; neither statement supplies
an all-level page-cap-to-theta coordinate theorem.  The resulting Habiro
component has
the distinguished compatible Habiro/disk lift \eqref{p5:eq:P-joint-J}, whose disk compression is
\begin{equation}
 \widehat Z_0(P;Q)=Q^{-3/2}\bigl(2-A(Q)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Proposition~\ref{p5:prop:P-ribbon-reconstruction} reconstructs the marked
genus-two surface and its integral intersection data; Proposition
\ref{p5:cert:marked-P-diagram} identifies the marked diagram.  Independently,
Proposition~\ref{p5:cert:P-page-self-gluing} supplies the exact page-adapted
decomposition.  The extended TQFT gluing law then gives
Theorem~\ref{p5:thm:P-finite-WRT}, hence the normalized equality with
$\tau_k(P)$ for every $k\ge2$.  The five-chain word
\eqref{p5:eq:P-AS-word}, its Maslov totals
\eqref{p5:eq:P-Maslov-totals}, and the finite quantum-$6j$ comparisons are
validation data only, as stated in
\cref{p5:firewall:P-page-theta-dictionary,p5:firewall:P-AS-root-dictionary}.

Those root values determine the Habiro component $J_P$ by Habiro's
all-root injectivity theorem.  Thus the compatible Habiro/disk lift uses
the all-level finite WRT theorem.  The
divisibility $h_m\in Q^n(Q)_n$ for $m\ge n+1$ constructs
the distinguished element $\widetilde J_P$ in the joint completion, and
\eqref{p5:eq:P-joint-projections} identifies its two coordinates.  Finally,
Theorem~\ref{p5:thm:P-joint-compression}, using the sourced oriented block
and the exceptional endpoint of
Proposition~\ref{p5:prop:poincare-endpoint}, computes its disk compression
as $Q^{-3/2}(2-A(Q))$.  These are exactly the two assertions of the
theorem.  The finite validation checks test the candidate word, phase, orientation,
endpoint, and printed AS coordinates.  The ribbon, group, symplectic,
Maslov, and finite-target checks are exact; the AS operator comparisons are
high-precision numerical checks.  No finite list of checks is used for the
all-$k$ gluing implication.
\end{proof}

The source roles are distinct: the signed ribbon presentation comes from
\cite{KashaevVirelizier,GMT}; the doubled-page cap from
\cite{LOT,Plamenevskaya}; the five-chain coordinates from
\cite{ArthamonovShakirov}; the orientation dictionary from
\cite{BakerHoffman,GukovManolescu}; the anomaly law from \cite{Hansen}; and
the unified and endpoint inputs from
\cite{Habiro,LawrenceZagier,GukovManolescu}.

%% file: P5/sections/04_habiro_descent.tex
\section{Arbitrary-genus Gram sewing and Habiro scalar descent}
\label{p5:chap:arbitrary-genus-habiro-descent}

The arbitrary-genus result is a closed-output theorem.  It first contracts
finite-root primal and cotest data to a scalar, then proves that the compatible
scalars assemble into one Habiro element independent of the chosen Heegaard
presentation.  It does not assert the existence of a prime-independent
boundary state.  The order of construction is
\[
\begin{gathered}
 \text{finite-root mapping cylinders}
 \longrightarrow \text{primal--cotest contraction}
 \\
 \longrightarrow \text{closed WRT scalar}
 \longrightarrow \text{Habiro descent}.
\end{gathered}
\]
Here \emph{primal} means the state space and \emph{cotest} means its chosen
algebraic dual, as made explicit below.  This order respects the distinction
between finite-root boundary
modules and closed scalars.  The finite TQFT gluing, integral-lattice, and
Heegaard inputs are those of
\cite{BHMV95,GilmerMasbaumLattices,AlagicLo}; the unified invariant and its
specialization are those of \cite{Habiro}.  In genus two the theta graph is
primary, while higher-genus theta/ladder coordinates are used only as
complete finite-root coordinate systems.

\subsection{The unimodular-\texorpdfstring{$C$}{C} Heegaard locus}

Let \(H_g\) be the standard genus-\(g\) handlebody, let
\(\Sigma_g=\partial H_g\), and fix the column-ordered symplectic basis
\[
 (a_1,\ldots,a_g,b_1,\ldots,b_g)
\]
of \(H_1(\Sigma_g;\Z)\).  The meridian Lagrangian is
\[
 L=\ker\bigl(H_1(\Sigma_g;\Z)\longrightarrow H_1(H_g;\Z)\bigr)
   =\langle a_1,\ldots,a_g\rangle .
\]
For the oriented Heegaard gluing
\(M_\phi=H_g^-\cup_\phi H_g^+\), write the action on columns as
\[
 \phi_*=
 \begin{pmatrix}A_\phi&B_\phi\\ C_\phi&D_\phi\end{pmatrix}
 \in\operatorname{Sp}_{2g}(\Z).
\]

The canonical homological calculation is the theorem on the homological data of
the companion boundary-object paper
\cite[Theorem~2.5]{MarkedHeegaardBoundaryModules2026}.  In the same
fixed column convention it states
\[
 H_1(M_\phi;\Z)
 \cong \frac{H_1(\Sigma_g;\Z)}{L+\phi_*L}
 \cong \frac{\Z^g}{C_\phi\Z^g}
 =\coker C_\phi
 \cong\coker C_\phi^{\mathsf T},
\]
with row-to-column map \([u]\mapsto[D_\phi u]\).  When
\(\det C_\phi\ne0\), the same theorem gives
\(|H_1(M_\phi;\Z)|=|\det C_\phi|\) and represents the row-coordinate
linking form by \(C_\phi^{-1}D_\phi\bmod\Z\).  We use only the following
closed-locus consequence.

\begin{corollary}[Integral-homology-sphere criterion]
\label{p5:cor:heegaard-ihs-gate}
The closed manifold \(M_\phi\) is an integral homology sphere if and only if
\(C_\phi\in\operatorname{GL}_g(\Z)\), equivalently
\(\det C_\phi=\pm1\).
\end{corollary}

Suppose \(h_-\) and \(h_+\) extend over the two handlebodies.  Their
symplectic matrices have the form
\[
 h_\pm=
 \begin{pmatrix}P_\pm&Q_\pm\\0&P_\pm^{-\mathsf T}\end{pmatrix},
 \qquad P_\pm\in\operatorname{GL}_g(\Z).
\]

\begin{proposition}[Double-coset stability of the homology criterion]
\label{p5:prop:c-block-double-coset}
One has
\[
 C(h_-\phi h_+)=P_-^{-\mathsf T}C_\phi P_+.
\]
Thus the Smith type of \(\coker C_\phi\), and in particular
unimodularity, descends to the handlebody double coset.
\end{proposition}

\begin{proof}
Block multiplication first gives \(C(\phi h_+)=C_\phi P_+\), then
\(C(h_-\phi h_+)=P_-^{-\mathsf T}C_\phi P_+\).  Both outside matrices are
integrally unimodular, so they are precisely changes of presentation
basis.
\end{proof}

\begin{scopefirewall}[The \(C\)-block is not a three-manifold invariant]
\label{p5:firewall:c-block-not-classifier}
The matrix \(C_\phi\) is only a presentation of first homology.  Torelli
mapping classes are invisible to the full symplectic matrix but can alter
the glued manifold and its quantum invariants.  No theorem below factors
\(J_{M_\phi}\), WRT, or the capped Heegaard scalar through \(C_\phi\).
Unimodularity specifies the domain of the scalar theorem; it does not
classify the manifold.
\end{scopefirewall}

\subsection{Finite-set polarized TQFT and exact sewing}

Let
\[
 \begin{gathered}
 \mathcal P=\{p:p\ge5\text{ is an odd prime}\},\qquad
 \zeta_p=e^{2\pi i/p},\qquad\quad\\
 A_p^{\mathrm{std}}=i e^{2\pi i/(4p)},
 \qquad (A_p^{\mathrm{std}})^4=\zeta_p.
 \end{gathered}
\]
At the standard root, let the coefficient field \(K_p^{\mathrm{std}}\)
contain the modular data
and let \(V^{\mathrm{pr}}_{g,p}\) be the finite fusion-consistent
trivalent-spine space.  Its algebraic dual is
\[
 W^{\mathrm{ct}}_{g,p}
 =\Hom_{K_p^{\mathrm{std}}}
   (V^{\mathrm{pr}}_{g,p},K_p^{\mathrm{std}}),
\]
with evaluation \(E_{g,p}(w,v)=w(v)\).  The superscripts
\(\mathrm{pr}\) and \(\mathrm{ct}\) distinguish the state and dual spaces;
they do not identify either space with its conjugate.
For a finite
\(F\subset\mathcal P\), take coordinatewise products
\[
 K_F^{\mathrm{std}}=\prod_{p\in F}K_p^{\mathrm{std}},\quad
 V^{\mathrm{pr}}_{g,F}=\prod_{p\in F}V^{\mathrm{pr}}_{g,p},\quad
 W^{\mathrm{ct}}_{g,F}=\prod_{p\in F}W^{\mathrm{ct}}_{g,p},
\]
and let \(E_{g,F}\) be the product pairing.  The transition maps are
coordinate deletions.

\begin{remark}[The standard and Gilmer--Masbaum root conventions]
\label{p5:rem:standard-gm-branches}
The auxiliary Gilmer--Masbaum (GM) skein parameter is
\[
 q_p^{\mathrm{GM}}=(A_p^{\mathrm{std}})^2
 =-e^{\pi i/p}=\zeta_p^{(p+1)/2}.
\]
Its integral coefficient ring is
\[
 \mathcal O_p^{\mathrm{GM}}=
 \begin{cases}
  \Z[\zeta_p],&p\equiv-1\pmod4,\\
  \Z[\zeta_{4p}],&p\equiv1\pmod4.
 \end{cases}
\]
If \(\mathcal S_{g,p}^{\mathrm{GM}}\) is the free primal lattice, the
correct integral cotest is
\[
 W_{g,p}^{\mathrm{GM,ct}}
 =\Hom_{\mathcal O_p^{\mathrm{GM}}}
   (\mathcal S_{g,p}^{\mathrm{GM}},\mathcal O_p^{\mathrm{GM}}).
\]
The Gilmer--Masbaum Hermitian gluing form identifies this cotest with the
conjugate sharp dual; it is not generally the ordinary primal lattice of
the oppositely oriented surface.  Thus the GM branch has its own kernel
\[
 B_{\widetilde\phi,p}^{\mathrm{GM}}(w,v)
 =E_{g,p}^{\mathrm{GM}}
  \bigl(w,\rho_{g,p}^{\mathrm{GM}}(\widetilde\phi)v\bigr),
\]
whereas \(B_{\widetilde\phi,p}^{\mathrm{Hdg}}\) below is defined directly
in the standard Heegaard branch.  We do not identify these uncontracted
kernels or their state spaces.  Their comparison is only between normalized
closed scalars on the integral-homology-sphere locus.

The smallest exact root check fixes the substitution.  At \(p=5\), the GM
total-dimension formula gives
\[
 -\frac5{(\zeta_5-\zeta_5^{-1})^2}=\frac{5-\sqrt5}{2},
 \qquad
 -\frac5{(q_5^{\mathrm{GM}}-(q_5^{\mathrm{GM}})^{-1})^2}
 =\frac{5+\sqrt5}{2}
 =(\mathcal D_5^{\mathrm{Hdg}})^2.
\]
Here \(q_5^{\mathrm{GM}}=\zeta_5^3\).  This checks which root enters the GM
formula; it does not claim a dimension mismatch between the two branches.
\end{remark}

\begin{proposition}[Finite-stage perfectness]
\label{p5:prop:finite-polarized-perfectness}
For every finite \(F\), the pairing \(E_{g,F}\) is perfect over the product
ring \(K_F^{\mathrm{std}}\).  Vacua, mapping-cylinder maps, pairings, and
coefficient rings commute with every coordinate-deletion map.  Hence the
finite stages form an inverse system of polarized primal--cotest pairs.
\end{proposition}

\begin{proof}
At one prime this is the defining finite-dimensional duality.  The central
idempotents of the finite product ring split every module into its
\(p\)-components, so the product of the component duality isomorphisms is
again an isomorphism.  All remaining assertions are coordinatewise.  The
rank may vary with \(p\); finite projectivity, not a fictitious constant
rank, is the relevant statement.
\end{proof}

Keeping these inverse systems as pro-objects retains their finite-stage
pairings and transition maps.  Their
set-theoretic inverse limits are
\[
 \varprojlim_FV^{\mathrm{pr}}_{g,F}
 =\prod_{p\in\mathcal P}V^{\mathrm{pr}}_{g,p},
 \qquad
 \varprojlim_FW^{\mathrm{ct}}_{g,F}
 =\prod_{p\in\mathcal P}W^{\mathrm{ct}}_{g,p}.
\]
The products are not thereby placed in perfect duality.

Let \(\widetilde{\MCG}(\Sigma_g)\) be the Maslov/weight extension on which
the finite TQFT acts honestly, and set
\[
 B^{\mathrm{Hdg}}_{\widetilde\phi,p}(w,v)
 =E_{g,p}\bigl(w,\rho^{\mathrm{Hdg}}_{g,p}
                    (\widetilde\phi)v\bigr).
\]
In finite fusion coordinates, denote the matrices of \(E\), \(\rho\), and
\(B\) by \(e_{g,F}\), \(r_{\widetilde\phi,F}\), and
\(b_{\widetilde\phi,F}\).  Thus
\(b_{\widetilde\phi,F}=e_{g,F}r_{\widetilde\phi,F}\), componentwise.
The superscript \(\mathrm{Hdg}\) marks the direct Heegaard normalization.

\begin{theorem}[Finite-set polarized Gram sewing]
\label{p5:thm:finite-gram-sewing}
For every finite \(F\), every genus, and all composable lifted mapping
cylinders,
\[
 b_{\id,F}=e_{g,F},\qquad
 b_{\widetilde\psi\widetilde\phi,F}
 =b_{\widetilde\psi,F}e_{g,F}^{-1}
  b_{\widetilde\phi,F}.
\]
These identities are covariant under independent complete fusion-tree
coordinate changes and commute with coordinate deletion.  They therefore
give an exact pro-equality: equality at every finite stage, with no inverse
metric on an infinite product.
\end{theorem}

\begin{proof}
Inserting the inverse Gram matrix between the two pairing kernels
recovers operator composition.  This is why the middle pairing must be
removed in the displayed product.

Functoriality gives
\(r_{\widetilde\psi\widetilde\phi,F}
 =r_{\widetilde\psi,F}r_{\widetilde\phi,F}\).  Hence
\[
 b_{\widetilde\psi,F}e_{g,F}^{-1}b_{\widetilde\phi,F}
 =e_{g,F}r_{\widetilde\psi,F}e_{g,F}^{-1}
  e_{g,F}r_{\widetilde\phi,F}
 =e_{g,F}r_{\widetilde\psi,F}r_{\widetilde\phi,F}.
\]
The identity case is immediate.  If primal and cotest coordinates change
by \(U\) and \(X\), respectively, then
\[
 e'=X^{\mathsf T}eU,\qquad r'=U^{-1}rU,\qquad
 b'=X^{\mathsf T}bU;
\]
substitution proves covariance.  Everything is componentwise over \(F\),
so deletion preserves the identities.
\end{proof}

\begin{theorem}[Continuous duals of products and the inverse system]
\label{p5:thm:no-infinite-product-riesz}
Finite-stage perfectness does not identify the pro-cotest
\(\prod_pW^{\mathrm{ct}}_{g,p}\) with the continuous scalar dual of
\(\prod_pV^{\mathrm{pr}}_{g,p}\).  After embeddings of the coefficient
fields in \(\C\) and extension of scalars, every continuous linear
functional on the product topology depends on only finitely many root
coordinates, whereas the pro-cotest contains families with infinitely
many nonzero coordinates.
\end{theorem}

\begin{proof}
Finite duality does not pass to this infinite product: a continuous
scalar functional can depend on only finitely many root coordinates.

Let \(\ell\) be a continuous linear functional on the product.  Continuity
at zero gives a basic product neighborhood on which \(\ell\) is bounded;
such a neighborhood restricts only a finite coordinate set \(F\).  For a
coordinate \(p\notin F\), the entire \(p\)-th vector space lies in that
neighborhood while all other coordinates vanish.  Scaling that vector
forces \(\ell\) to vanish on the \(p\)-th coordinate.  Hence \(\ell\) has
finite support.  A product cotest with one nonzero component at every
prime does not.  Thus inverse Gram matrices in
Theorem~\ref{p5:thm:finite-gram-sewing} can only mean finite-stage
inverses.
\end{proof}

At genus two, every displayed finite-root kernel is written primarily in
the theta basis.  A complete quotient-first recoupling changes the primal
basis and the cotest contragrediently, so the pairing and the kernel are
unchanged.  This is coordinate independence of an already-defined finite
TQFT operator; it is not a single rational theta matrix specializing at
all primes.

\subsection{Capping before descent}

Let \(|0\rangle\in V^{\mathrm{pr}}_{g,p}\) be the positive handlebody
vacuum and let \(\langle0|\in W^{\mathrm{ct}}_{g,p}\) be the normalized
negative handlebody cotest.  Write \(\mathcal D_p\) for the total quantum
dimension of the chosen finite-level theory.  Keep anomaly and total-dimension factors in
their one-dimensional normalization lines until contraction.  For
\(g\ge1\), define
\[
 \mathcal A^{\mathrm{std}}_{g,p}(\phi)
 =\mathcal D_p^{g-1}
   \langle0|\rho^{\mathrm{Hdg}}_{g,p}(\widetilde\phi)|0\rangle,
\]
with the coherent lift/weight correction of the normalized TQFT, and set
\(\mathcal A^{\mathrm{std}}_{0,p}(S^3)=1\).

\begin{theorem}[Finite-root capped Heegaard theorem]
\label{p5:thm:finite-root-capped-heegaard}
For every \(p\in\mathcal P\) and every genus,
\[
 \mathcal A^{\mathrm{std}}_{g,p}(\phi)
 =\operatorname{WRT}^{\mathrm{Hdg}}_p(M_\phi).
\]
The scalar is invariant under coherently normalized left and right
handlebody actions, Heegaard stabilization and destabilization, and
simultaneous contragredient theta/ladder transport.  Its finite-root tuples
commute with coordinate deletion.
\end{theorem}

\begin{proof}
Apply the gluing axiom to the fully capped cylinder.  The resulting
identification, and the invariance checks below, concern closed scalars.

The Blanchet--Habegger--Masbaum--Vogel (BHMV) cobordism-composition axiom,
the identification of the empty-surface
space with the ground ring, and the interpretation of a closed cobordism as
a scalar \cite[\S1.A]{BHMV95} identify the fully capped mapping cylinder with
the normalized WRT invariant.  Thus the normalized Heegaard definition is
precisely the displayed vacuum coefficient; the Gram kernel makes the boundary contraction
explicit.  A mapping class extending over either handlebody only changes
that handlebody's parameterization.  Its central character is canceled by
the inverse character in the normalization line.  Stabilization glues in a
canceling genus-one pair: the numerator and the normalized \(S^3\) cap
acquire the same local factor, so the quotient is unchanged.  A complete
basis change cancels between the primal and cotest.  These are equalities
of the fully contracted scalar, and all are rootwise.  The integral lattices
and complete fusion-coordinate realizations are those of
\cite{GilmerMasbaumLattices,AlagicLo}.
\end{proof}

\begin{scopefirewall}[Normalization away from the IHS locus]
\label{p5:firewall:finite-normalization-away-ihs}
The superscript \(\mathrm{Hdg}\) records the normalization of the direct
Heegaard source.  BHMV/GM conventions can carry an additional total-dimension
power when \(b_1>0\).  The comparison below is made only on the
integral-homology-sphere locus, where the normalized closed scalars agree;
no equality of the two conventions is claimed for arbitrary closed
three-manifolds.
\end{scopefirewall}

The next two propositions are imported from the companion paper on integral
root fibers and closed factorizations
\cite[Propositions~9.1--9.2]{IntegralRootFibresClosedFactorizations2026}.
They specify the closed cap used here; their proofs remain in that paper.

In those interfaces \(M\) is an oriented integral homology sphere,
\(A=Q^{1/4}\), and the ordinary-skein cap is the full-IHS map of
Garoufalidis--L\^e, arXiv:2307.09135v2.  The companion proof gives the
fundamental-color sign, the linear extension and both Kauffman relations
in this convention.  Write \(\mathscr H=\widehat{\Z[Q]}_{\mathrm H}\)
for the ordinary Habiro ring.  The integral target of this cap is
\(\mathscr H_A=\mathscr H\otimes_{\mathbb Z[Q^{\pm1}]}
\mathbb Z[A^{\pm1}]\); its pure even source is only a
\(\mathbb Z[Q^{\pm1}]\)-module.  The generic pairing uses
\(\mathcal K=\mathscr H_A\otimes_{\mathbb Z[A^{\pm1}]}
\mathbb Q(A^{1/2})\).  Root evaluation is taken on \(\mathscr H\)
before this extension, not on the whole generic target.

The two further constructions in the comparison are the
L\^e--Murakami--Ohtsuki (LMO) invariant, whose
\(\mathfrak{sl}_2\) evaluation gives a perturbative closed scalar, and the
Gelfand--Naimark--Segal (GNS) construction from the cap pairing.  The
\emph{operational pairing} means the evaluation obtained by composing
the geometric cap maps in the companion paper.  Only their empty-skein
values are compared here.

\Needspace{4\baselineskip}
\begin{proposition}[Pure Habiro vacuum interface]
\label{p5:prop:pure-habiro-vacuum-interface}
For an integral homology sphere \(M\), the ordinary-skein Habiro cap
restricts on the even root-lattice sector to the ordinary Habiro ring, and
the empty skein maps to \(J_M\).  At every root \(\xi\), its value is
Habiro's normalized \(SU(2)\) WRT invariant.  When the chosen fourth root
\(A=\xi^{1/4}\) is itself primitive of odd order, this agrees with the
normalized \(SO(3)\) sector.  With \(Q=e^h\), its expansion is the closed
\(\mathfrak{sl}_2\) LMO/Ohtsuki scalar.
\end{proposition}

This is precisely the companion pure-vacuum proposition
\cite[Proposition~9.1]{IntegralRootFibresClosedFactorizations2026}; it is a
scalar cap statement, not an integral all-root boundary-state theorem.

\begin{proposition}[Operational/GNS vacuum interface]
\label{p5:prop:gns-operational-agreement-interface}
For an integral homology sphere, on the raw empty-skein geometric domain,
after the companion coefficient
inclusion from the Habiro ring into the companion coefficient extension \(\mathcal K\), the
operational pairing and the GNS pairing are the same scalar \(J_M\).  The
identification reverses state/cotest variance through the same-oriented
opposite equivalence: it interchanges the state and dual roles while
keeping the orientation of the underlying manifold fixed.  It uses neither
orientation reversal of \(M\) nor
the substitution \(Q\mapsto Q^{-1}\).
\end{proposition}

This is precisely the companion operational-agreement proposition
\cite[Proposition~9.2]{IntegralRootFibresClosedFactorizations2026}.  It is not asserted to descend
to the two variance-reversed radical quotients; such a descent would require
a separate density or radical-comparison theorem.

\begin{lemma}[Odd-prime integral-homology-sphere bridge]
\label{p5:lem:odd-prime-ihs-bridge}
If \(C_\phi\) is unimodular, then
\[
 \mathcal A^{\mathrm{std}}_{g,p}(\phi)
 =\tau'_p(M_\phi)=\tau_{\zeta_p}(M_\phi),
\]
where \(\tau'_p\) is the odd-level \(SO(3)\) invariant and
\(\tau_{\zeta_p}\) is Habiro's \(sl_2\)-normalized scalar.
\end{lemma}

\begin{proof}
Corollary~\ref{p5:cor:heegaard-ihs-gate} puts \(M_\phi\) on the integral
homology-sphere locus.  In the standard root convention, the normalized
Heegaard \(SO(3)\) formula equals its surgery formula.  Habiro's odd-level
comparison theorem \cite{Habiro} identifies that surgery scalar with
\(\tau_{\zeta_p}\), with \(S^3=1\).  Every comparison is made after both
boundary caps have been contracted.
\end{proof}

For later comparison with the physical/common GM branch, define only at
the scalar level
\[
 \sigma_p(\zeta_p)=\zeta_p^{(p+1)/2},\qquad
 q_p^{\mathrm{com}}=\sigma_p(\zeta_p),\qquad
 \mathcal A^{\mathrm{com}}_{g,p}
 =\sigma_p(\mathcal A^{\mathrm{std}}_{g,p}).
\]
Then
\(
 \sigma_p^{-1}(\mathcal A^{\mathrm{com}}_{g,p})
 =\mathcal A^{\mathrm{std}}_{g,p}
\).
No state-space intertwiner is asserted: the automorphism is applied only
after both boundary caps have been contracted.

\subsection{The arbitrary-genus Habiro scalar}

Recall
\[
 \widehat{\Z[Q]}_{\mathrm H}
 =\varprojlim_N\Z[Q]/((Q)_N),\qquad
 (Q)_N=\prod_{j=1}^N(1-Q^j).
\]
Polynomial evaluation at any root of unity \(\xi\) extends to a map
\(\operatorname{Ev}_\xi:\widehat{\Z[Q]}_{\mathrm H}\to\Z[\xi]\).

\begin{theorem}[Arbitrary-genus Heegaard--Habiro scalar descent]
\label{p5:thm:arbitrary-genus-habiro-descent}
Let \(g\ge0\) and let \(\phi\in\MCG(\Sigma_g)\) have unimodular block
\(C_\phi\).  There is a unique scalar
\[
 \mathfrak Z_g^{\mathrm{cyc}}(\phi)
 :=J_{M_\phi}\in\widehat{\Z[Q]}_{\mathrm H}
\]
such that, for every root of unity \(\xi\),
\[
 \operatorname{Ev}_\xi
   \mathfrak Z_g^{\mathrm{cyc}}(\phi)=\tau_\xi(M_\phi).
\]
At every odd prime \(p\ge5\),
\[
 \operatorname{Ev}_{\zeta_p}J_{M_\phi}
 =\mathcal A^{\mathrm{std}}_{g,p}(\phi)
 =\sigma_p^{-1}\bigl(\mathcal A^{\mathrm{com}}_{g,p}(\phi)\bigr).
\]
The family of primitive odd-prime values already determines
\(J_{M_\phi}\) uniquely.
\end{theorem}

\begin{proof}
 The construction has an existence half and a uniqueness half.  Habiro's
admissible surgery presentation gives a convergent cyclotomic element and
presentation independence makes it topological; the capped Heegaard bridge
identifies its odd-prime values.  Uniqueness is a separate limit-point
argument in the Habiro topology, not an interpolation assertion in the
product of root fields.

By Corollary~\ref{p5:cor:heegaard-ihs-gate}, \(M_\phi\) is an integral
homology sphere.  Choose Habiro's admissible presentation \cite{Habiro} by an
algebraically split link \(L=L_1\cup\cdots\cup L_m\) with framings
\(f_i\in\{\pm1\}\).  If \(L^0\) is the zero-framed link and \(\omega^{-f_i}\) is Habiro's
surgery color for the framing \(f_i\), set
\[
 J_{M_\phi}=J_{L^0}(\omega^{-f_1},\ldots,\omega^{-f_m}).
\]
Habiro's colored-link divisibility makes this series converge in the
cyclotomic completion \cite{Habiro}.  The twist-functional identity and
Hoste-move theorem in the same source make it independent of the admissible
presentation, and its specialization theorem gives
\(\operatorname{Ev}_\xi J_{M_\phi}=\tau_\xi(M_\phi)\) at every root.
Proposition~\ref{p5:prop:pure-habiro-vacuum-interface} identifies this same
element with the empty-skein closed cap; Proposition
\ref{p5:prop:gns-operational-agreement-interface} identifies the raw
operational and GNS vacuum coefficients with it, without changing
orientation or inverting \(Q\).
The unimodularity criterion verifies the IHS hypothesis of both imported interfaces,
and the comparison is on empty skeins before either radical quotient.
This cap identification uses the companion's signed ordinary-skein map;
the existence and all-root specialization above use Habiro's unified
closed invariant independently.
Lemma~\ref{p5:lem:odd-prime-ihs-bridge} supplies the capped Heegaard
equality; Galois naturality is applied only after contraction.

For uniqueness from odd primes, let
\(S=\{\zeta_p:p\in\mathcal P\}\).  In Habiro's adjacency topology every
\(\zeta_p\) is adjacent to \(1\), because its quotient by \(1\) has prime
order.  Hence \(1\) is a limit point of \(S\).  Habiro's limit-point
injectivity theorem \cite{Habiro} makes
\[
 \widehat{\Z[Q]}_{\mathrm H}\longrightarrow
 \prod_{p\in\mathcal P}\Z[\zeta_p]
\]
injective.  Therefore the primitive-prime values determine the scalar.
\end{proof}

\begin{corollary}[Topological descent and elementary operations]
\label{p5:cor:habiro-topological-descent}
On the unimodular-\(C\) locus, \(\mathfrak Z_g^{\mathrm{cyc}}\) is
invariant under handlebody double cosets and Heegaard stabilization.  It
depends only on the oriented integral homology sphere and satisfies
\[
 J_{M\#N}=J_MJ_N,\qquad J_{S^3}=1,\qquad
 J_{-M}(Q)=J_M(Q^{-1}).
\]
\end{corollary}

\begin{proof}
Double-coset moves and stabilization preserve the oriented glued manifold,
and the unified invariant is presentation independent.  The three formulas
are respectively Habiro's connected-sum, normalization, and orientation
identities \cite{Habiro}.
\end{proof}

\begin{scopefirewall}[Root-product existence is not Habiro coherence]
\label{p5:firewall:root-product-not-habiro}
The target \(\prod_p\Z[\zeta_p]\) is larger than the image used in
Theorem~\ref{p5:thm:arbitrary-genus-habiro-descent}.  Arbitrary finite
prime interpolation does not prove that a root tuple comes from one
Habiro element.  Existence here follows from the unified invariant of the
closed manifold; uniqueness then follows from limit-point injectivity.
\end{scopefirewall}

\subsection{Literal common cyclotomic and Taylor approximants}

\begin{lemma}[Successive Habiro lifting]
\label{p5:lem:successive-habiro-lifting}
Every \(f\in\widehat{\Z[Q]}_{\mathrm H}\) admits an expansion
\[
 f(Q)=\sum_{n=0}^{\infty}f_n(Q)(Q)_n,
 \qquad f_n(Q)\in\Z[Q].
\]
\end{lemma}

\begin{proof}
Inductively choose a polynomial representative modulo \(((Q)_N)\).

If
\(P_N=\sum_{n<N}f_n(Q)(Q)_n\) represents the \(N\)-th coordinate, then a
representative at level \(N+1\) differs from \(P_N\), modulo
\(((Q)_{N+1})\), by a multiple \(f_N(Q)(Q)_N\), because
\(((Q)_N)\) is principal.  The compatible partial sums define \(f\).
\end{proof}

Fix such an expansion and put
\[
 P_N(f;Q)=\sum_{n=0}^{N-1}f_n(Q)(Q)_n\in\Z[Q].
\]
Let \(\iota_1:\widehat{\Z[Q]}_{\mathrm H}\to\Z[[Q-1]]\) be the Taylor
expansion map at \(Q=1\).

\begin{theorem}[Common cyclotomic--Ohtsuki approximants]
\label{p5:thm:common-cyclotomic-ohtsuki-approximants}
The same polynomial \(P_N(f;Q)\) satisfies both:
\begin{enumerate}
\item if \(\xi\) has order \(r\le N\), then
\(P_N(f;\xi)=\operatorname{Ev}_\xi(f)\);
\item at \(Q=1\),
\[
 \iota_1(f)-P_N(f;Q)\in(Q-1)^N\Z[[Q-1]].
\]
\end{enumerate}
For \(f=J_{M_\phi}\), the Taylor coordinate is the Ohtsuki series.  Thus
every integral-homology-sphere Heegaard word, in every genus, has one
polynomial sequence simultaneously giving exact values on growing finite
root sets and growing Taylor accuracy.
\end{theorem}

\begin{proof}
Both approximation properties follow from the same omitted tail.
For \(n\ge r\), the factor \(1-Q^r\) occurs in \((Q)_n\), so every omitted
term vanishes at an \(r\)-th root.  Each of the \(n\) factors of \((Q)_n\)
is divisible by \(Q-1\), so the tail beginning at \(n=N\) has Taylor order
at least \(N\).  Habiro's Taylor theorem \cite{Habiro} identifies
\(\iota_1(J_M)\) with the Ohtsuki series.
\end{proof}

\begin{scopefirewall}[Habiro descent does not imply disk convergence]
\label{p5:firewall:habiro-descent-no-disk}
The construction above does not by itself supply a \(Q\)-adically
convergent series at \(Q=0\) for a general integral homology sphere, nor
does it prove that the approximants \(P_N\) are \(Q\)-adically Cauchy.
Every cyclotomic factor \((Q)_n\) has constant term \(1\).  Therefore the
filtration forcing convergence in the Habiro completion does not force the
orders at \(Q=0\) to increase.  A separate argument is required for any
manifold-specific disk series.  The genuine global impossibility theorem
for a continuous polynomial-preserving map from the whole Habiro ring to
\(\Z[[Q]]\) is
Corollary~\ref{p5:cor:no-global-habiro-disk-map}.
\end{scopefirewall}

\Needspace{4\baselineskip}
\begin{scopefirewall}[What the arbitrary-genus theorem closes]
\label{p5:firewall:arbitrary-genus-scalar-scope}
The arbitrary-genus closed scalar, its double-coset and stabilization
descent, and its common cyclotomic--Ohtsuki approximants are proved on the
unimodular-\(C\) locus.  This does not construct a strict all-prime
longitude-twist boundary state, an infinite-product Riesz duality, a
generic-\(Q\) handlebody state, a non-IHS vector of
\(\operatorname{Spin}^c\) blocks, or a disk function.  Those are logically
separate questions.
\end{scopefirewall}

%% file: P5/sections/05_radial_comparison.tex
\section{Radial comparison with plumbing
\texorpdfstring{$\widehat Z$}{Z-hat}}
\label{p5:chap:zhat-radial-comparison}

The closed scalar is now available.  On a specified negative-definite
plumbing class, an independently defined disk block has a radial endpoint
that can be compared with it.  After matching the conventions, we show
why even these endpoints do not determine the disk series.  The comparison
gives no map from the Habiro ring to disk series.

The proof combines the arbitrary-genus scalar descent
of Section~\ref{p5:chap:arbitrary-genus-habiro-descent} with the analytic
radial theorem of \cite{Murakami}.  The convention match is checked against
\cite{GPPV1701,GukovManolescu,Habiro}.  No formal interchange of a root
limit and an unsourced infinite sum is used.

\subsection{The exact plumbing and radial hypotheses}

Let \(\Gamma=(V,E,(w_v)_{v\in V})\) be a finite weighted tree and let its
intersection matrix be
\[
 W_{vv}=w_v,\qquad
 W_{uv}=\begin{cases}
 1,&\{u,v\}\in E,\\
 0,&\{u,v\}\notin E.
 \end{cases}
\]
The oriented manifold \(M(\Gamma)\) is the surgery-oriented boundary of
the corresponding four-dimensional plumbing.  Throughout the positive
radial theorem, assume
\[
 W<0,\qquad \det W=\pm1.
\]
It follows that \(M(\Gamma)\) is an integral homology sphere.

For \(v\in V\), write
\[
 \overline v=\{u:\{u,v\}\in E,\ \deg(u)=1\},\qquad
 V_{\ge3}=\{v:\deg(v)\ge3\}.
\]
The analytic hypothesis is exactly
\begin{equation}
 |\overline v|+2-\deg(v)>0
 \qquad(v\in V_{\ge3}).
 \label{p5:eq:murakami-leaf-condition}
\end{equation}
It is not the stronger nearby figure condition that quantifies over all
vertices.

\paragraph{A concrete four-vertex test.}
The example used below is the star with one central vertex
and three leaves.  Its plumbing matrix is small enough that definiteness and
unimodularity can be checked directly, and it displays the comparison at
issue: the same closed manifold has a finite-root scalar,
an all-root Habiro element, and a radial value of an independently defined
disk block.  The matrix check supplies the topological hypotheses; the
radial theorem is the separate step that relates the disk endpoint to the
closed scalar.  Thus the example illustrates the output chain without
suggesting a general map from Habiro elements to disk series.

For \(k\ge3\), put
\[
 \zeta_k=e^{2\pi i/k},\qquad Q_k(t)=\zeta_ke^{-t}\quad(t>0),
\]
and freeze the lifted logarithm
\[
 \log Q_k(t)=\frac{2\pi i}{k}-t.
\]
Thus
\(Q_k(t)^{1/2}=\zeta_{2k}e^{-t/2}\).  Every fractional power below uses
this lift, and
\[
 \operatorname{Rad}_{Q\to\zeta_k}F(Q)
 =\lim_{t\downarrow0}F(Q_k(t)).
\]

\subsection{The two normalization bridges}

Let \(\operatorname{WRT}^{\mathrm{Mur}}_k\) denote Murakami's normalized
invariant \cite{Murakami}, and let
\(\tau^{\mathrm{Hab}}_{\zeta_k}\) be Habiro's \(sl_2\) normalization
\cite{Habiro}.

\begin{lemma}[WRT convention bridge]
\label{p5:lem:wrt-convention-bridge}
With
\[
 Q=\zeta_k,\qquad Q^{1/2}=\zeta_{2k},\qquad
 Q^{1/4}=\zeta_{4k},
\]
one has, for every integral homology sphere \(Y\),
\[
 \operatorname{WRT}^{\mathrm{Mur}}_k(Y)
 =\tau^{\mathrm{Hab}}_{\zeta_k}(Y).
\]
\end{lemma}

\begin{proof}
Murakami's plumbing formula uses the surgery normalization of
Gukov--Pei--Putrov--Vafa \cite{GPPV1701,Murakami}.  Its colors are
\(n=1,\ldots,k-1\), its quantum
dimension is
\[
 [n]=\frac{Q^{n/2}-Q^{-n/2}}{Q^{1/2}-Q^{-1/2}},
\]
and its framing eigenvalue is \(Q^{(n^2-1)/4}\).  Habiro's Kirby color is
\(\Omega_k=\sum_{i=0}^{k-2}[i+1]V_i\), its twist on \(V_i\) is
\(Q^{i(i+2)/4}\), and its surgery value is divided by the same evaluations
of the \(+1\)- and \(-1\)-framed Kirby-colored unknots.  Under \(n=i+1\),
the colors, dimensions, twists, inertia normalizations, and surgery
orientation agree term by term.  On an integral homology sphere the
fourth-root choice drops out, so the normalized scalars coincide.
\end{proof}

Let \(\widehat Z_\Gamma\) denote Murakami's plumbing block
\cite{Murakami}, and let \(\widehat Z_0\) denote the unique IHS block in
the convention of Gukov--Manolescu \cite{GukovManolescu}.

\begin{lemma}[Plumbing-block convention bridge]
\label{p5:lem:plumbing-block-convention-bridge}
For a negative-definite unimodular plumbing tree,
\[
 \widehat Z_\Gamma(Q)=\widehat Z_0(M(\Gamma);Q)
\]
with the full monomial prefactor and with exactly one factor \(2^{-|V|}\).
\end{lemma}

\begin{proof}
Put \(s=|V|\).  The coefficient-sum formula of
Gukov--Manolescu \cite{GukovManolescu} has
prefactor
\[
 2^{-s}(-1)^\pi Q^{(3\sigma-\sum_vw_v)/4}.
\]
Here \(\pi\) is the number of positive eigenvalues of \(W\) and
\(\sigma\) is its signature.
Negative definiteness gives \(\pi=0\) and \(\sigma=-s\), so this becomes
\[
 2^{-s}Q^{-\sum_v(w_v+3)/4},
\]
which is the Murakami prefactor.  Both coefficient-sum formulas use the
sum of the inner and outer Laurent expansions in every variable.  In the
contour form, the Gukov--Manolescu principal value is averaged; Murakami uses the
unaveraged sum and compensates by the displayed \(2^{-s}\).  Hence no
second factor is present.  Finally, unimodularity gives
\(W\Z^V=\Z^V\), so the sole theta coset
\(2W\Z^V+a\), \(a\equiv\delta\pmod2\), is
\(2\Z^V+\delta\), exactly the lattice in the Murakami definition.
The vector \(\delta\) records the vertex degrees, and \(a\) is a
representative of the block's parity class.
\end{proof}

\begin{theorem}[Murakami radial theorem in the fixed conventions]
\label{p5:thm:murakami-radial-source}
If \(W<0\), \(\det W=\pm1\), and
\eqref{p5:eq:murakami-leaf-condition} holds, then for every \(k\ge3\),
\[
 \operatorname{WRT}^{\mathrm{Mur}}_k(M(\Gamma))
 =\frac{
  \operatorname{Rad}_{Q\to\zeta_k}\widehat Z_\Gamma(Q)}
 {2(\zeta_{2k}-\zeta_{2k}^{-1})}.
\]
\end{theorem}

\begin{proof}
This is \cite[Theorem~1.2 and Corollary~6.4]{Murakami}.
That theorem assumes a negative-definite unimodular tree
and states the leaf condition precisely
for \(v\in V_{\ge3}\).  Lemma~\ref{p5:lem:wrt-convention-bridge} fixes the
closed-scalar normalization and root, while
Lemma~\ref{p5:lem:plumbing-block-convention-bridge} fixes the disk block
and its single \(2^{-s}\) factor.  These substitutions give the displayed
formula without an additional normalization constant.
\end{proof}

\begin{scopefirewall}[No unsourced exchange of limit and sum]
\label{p5:firewall:no-formal-radial-exchange}
The derivation in \cite[Appendix~A, equations~(A.27)--(A.28)]{GPPV1701}
assumes the indicated interchange of regularization and root limits; that
assumption is not a proof input here.  Murakami subsequently proved the
weighted radial relation for general negative-definite plumbing trees
\cite[Theorem~1.2]{MurakamiGPPV2024}.  The analytic input to our comparison
remains Theorem~\ref{p5:thm:murakami-radial-source}, with its declared
plumbing hypotheses.
\end{scopefirewall}

More precisely, the later theorem allows nonunimodular linking matrices
and removes the leaf condition.  Its radial limit is taken \emph{after}
the finite weighted sum over plumbing labels; it does not assert that each
individual block has a radial limit.  On the unimodular locus there is one
block label, so this distinction disappears, but we do not enlarge the
theorems below.  The closed scalar, fractional-power lift, and block
normalization remain those fixed by the two preceding convention bridges.

\subsection{The arbitrary-genus radial comparison}

The preceding theorem supplies the analytic radial endpoint for one plumbing
presentation.  The next theorem changes only the topological presentation:
the same closed manifold is represented by an arbitrary-genus Heegaard word,
and its closed invariant is carried through the Habiro specialization to the
Heegaard scalar.  No new radial convergence statement is introduced here;
the plumbing hypotheses remain in force while the Heegaard genus and splitting
are allowed to vary.

\begin{theorem}[Heegaard--Habiro--\(\widehat Z\) radial comparison]
\label{p5:thm:heegaard-habiro-zhat-radial}
Let \(\Gamma\) satisfy the hypotheses of
Theorem~\ref{p5:thm:murakami-radial-source}.  Let \(\phi\) be any
genus-\(g\) Heegaard word and fix an orientation-preserving diffeomorphism
\[
 M_\phi\cong M(\Gamma).
\]
Then \(C_\phi\) is unimodular and, for every \(k\ge3\),
\[
 \boxed{
 \operatorname{Rad}_{Q\to\zeta_k}\widehat Z_\Gamma(Q)
 =2(\zeta_{2k}-\zeta_{2k}^{-1})
  \operatorname{Ev}_{\zeta_k}
  \mathfrak Z_g^{\mathrm{cyc}}(\phi).}
\]
At every odd prime \(p\ge5\), this is
\[
 \boxed{
 \operatorname{Rad}_{Q\to\zeta_p}\widehat Z_\Gamma(Q)
 =2(\zeta_{2p}-\zeta_{2p}^{-1})
  \mathcal A^{\mathrm{std}}_{g,p}(\phi).}
\]
Both identities are independent of the genus and of the chosen Heegaard
splitting.
\end{theorem}

\begin{proof}
 Follow the invariant through a closed-scalar chain: plumbing block to WRT,
orientation-preserving identification to the Heegaard manifold, and Habiro
specialization to the finite-root Heegaard scalar.  The prime-level formula
uses the separate odd-prime bridge.  Since every step is a closed invariant
identity, genus and splitting choices disappear only after contraction.

The plumbing is unimodular, so its boundary is an integral homology sphere;
Corollary~\ref{p5:cor:heegaard-ihs-gate} therefore makes \(C_\phi\)
unimodular.  The orientation-preserving identification,
Lemma~\ref{p5:lem:wrt-convention-bridge}, the radial source theorem, and
Habiro specialization give the chain of exact closed-scalar equalities
\[
 \frac{
 \operatorname{Rad}_{Q\to\zeta_k}\widehat Z_\Gamma(Q)}
 {2(\zeta_{2k}-\zeta_{2k}^{-1})}
 =\tau_{\zeta_k}(M(\Gamma))
 =\tau_{\zeta_k}(M_\phi)
 =\operatorname{Ev}_{\zeta_k}J_{M_\phi}.
\]
The denominator is nonzero for \(k\ge3\), which proves the first formula.
At an odd prime, apply
Lemma~\ref{p5:lem:odd-prime-ihs-bridge} for the second.  Habiro's scalar
and normalized WRT depend only on the oriented closed manifold, and
Corollary~\ref{p5:cor:habiro-topological-descent} gives explicit
double-coset and stabilization descent.  Thus the result is independent of
the Heegaard genus.
\end{proof}

\begin{corollary}[Radial endpoint invariance]
\label{p5:cor:radial-endpoint-invariance}
If \(\Gamma\) and \(\Gamma'\) both satisfy the hypotheses and bound the same
oriented integral homology sphere, then, for every \(k\ge3\),
\[
 \operatorname{Rad}_{Q\to\zeta_k}\widehat Z_\Gamma(Q)
 =\operatorname{Rad}_{Q\to\zeta_k}\widehat Z_{\Gamma'}(Q).
\]
\end{corollary}

\begin{proof}
Apply Theorem~\ref{p5:thm:heegaard-habiro-zhat-radial} to both plumbings.
The right side is the same multiple of the same Habiro evaluation.
\end{proof}

The corollary identifies radial endpoints, not the two disk series.
Proposition~\ref{p5:prop:radial-endpoints-nonunique} below shows why the latter
inference is false.

\subsection{The non-Poincar\'e witness
\texorpdfstring{$\Sigma(2,3,7)$}{Sigma(2,3,7)}}

Consider the star-shaped plumbing with central weight \(-1\) and leaf
weights \(-2,-3,-7\):
\[
 W_{237}=
 \begin{pmatrix}
 -1&1&1&1\\
 1&-2&0&0\\
 1&0&-3&0\\
 1&0&0&-7
 \end{pmatrix}.
\]
With the fixed surgery orientation its boundary is
\(\Sigma(2,3,7)=S^3_{-1}(T_{2,3})\).

\begin{lemma}[The \(\Sigma(2,3,7)\) plumbing hypotheses]
\label{p5:lem:sigma237-plumbing-guards}
The matrix \(W_{237}\) is negative definite, has determinant \(1\), and
its graph satisfies \eqref{p5:eq:murakami-leaf-condition}.
\end{lemma}

\begin{proof}
Let \(D=\operatorname{diag}(-2,-3,-7)\).  Its Schur complement in
\(W_{237}\) is
\[
 -1-(1,1,1)D^{-1}(1,1,1)^{\mathsf T}
 =-1+\frac12+\frac13+\frac17=-\frac1{42}.
\]
Since \(D<0\) and the complement is negative, the Schur-complement
criterion gives \(W_{237}<0\).  Moreover
\[
 \det W_{237}=\det(D)(-1/42)=(-42)(-1/42)=1.
\]
The only vertex of degree at least three is the center.  It has three
adjacent leaves and degree three, so its leaf quantity is
\(3+2-3=2>0\).
\end{proof}

\begin{corollary}[Arbitrary-genus \(\Sigma(2,3,7)\) comparison]
\label{p5:cor:arbitrary-genus-sigma237}
For any orientation-compatible genus-\(g\) presentation
\(M_\phi\cong\Sigma(2,3,7)\) and every odd prime \(p\ge5\),
\[
 \operatorname{Rad}_{Q\to\zeta_p}
 \widehat Z_0(\Sigma(2,3,7);Q)
 =2(\zeta_{2p}-\zeta_{2p}^{-1})
  \mathcal D_p^{g-1}
  \langle0|\rho^{\mathrm{Hdg}}_{g,p}(\widetilde\phi)|0\rangle.
\]
In the fixed branch, the full block begins
\[
 \widehat Z_0(\Sigma(2,3,7);Q)
 =Q^{1/2}
  (1-Q-Q^5+Q^{10}-Q^{11}+Q^{18}+Q^{30}-Q^{41}+\cdots).
\]
\end{corollary}

\begin{proof}
Lemma~\ref{p5:lem:sigma237-plumbing-guards} verifies every hypothesis of
Theorem~\ref{p5:thm:heegaard-habiro-zhat-radial}.  Applying that theorem
and then expanding the definition of
\(\mathcal A^{\mathrm{std}}_{g,p}\) gives the first formula.  The
plumbing-block convention bridge identifies the disk series with the unique
IHS block \(\widehat Z_0\).  Substitution of the eight nonzero residue
classes modulo \(84\) in the coefficient-sum formula gives exponents
\(0,1,5,10,11,18,30,41\) and signs
\(+,-,-,+,-,+,+,-\), proving the displayed initial expansion with its
\(Q^{1/2}\) prefactor.
\end{proof}

The full monomial normalization is essential.  If
\[
 F_{\mathrm{mock7}}(Q)=Q^{1/168}(1-Q-Q^5+\cdots),
\]
then
\[
 \widehat Z_0=Q^{83/168}F_{\mathrm{mock7}},\qquad
 \frac{83}{168}+\frac1{168}=\frac12.
\]
The additive exceptional term in the Brieskorn decomposition occurs for
\(\Sigma(2,3,5)\), not for \(\Sigma(2,3,7)\); the latter is the pure
false-theta branch.

\subsection{The exact Bailey matched-order lift}

The subsection follows one concrete closed-manifold witness from topology to
analysis.  The verified plumbing data first identify the normalized
false-theta block; the periodic character and finite Bailey kernel then give
an exact polynomial identity at roots of unity.  A separate radial theorem
turns that identity into the endpoint formula, while the order-two and
order-three residue tests are kept afterward as an obstruction to treating
the matched finite polynomials as one common projective tower.

Let \(\chi:\Z\to\{-1,0,1\}\) have period \(84\), with
\[
\begin{aligned}
 \chi(n)=+1&\quad(n\equiv1,41,55,71\!\!\pmod{84}),\\
 \chi(n)=-1&\quad(n\equiv13,29,43,83\!\!\pmod{84}),
\end{aligned}
\]
and zero otherwise.  Put
\[
 F(Q)=\sum_{n\ge0}\chi(n)Q^{(n^2-1)/168},\qquad
 \widehat Z_0(\Sigma(2,3,7);Q)=Q^{1/2}F(Q).
\]
For a primitive root \(\zeta_N^M\), \((M,N)=1\), the radial branch is
\[
 Q=\exp(2\pi iM/N-t),\qquad
 \log Q=2\pi iM/N-t.
\]
In particular, \((\zeta_N^M)^{1/2}\) below means \(e^{\pi iM/N}\).

\begin{theorem}[Exact \(237\) Bailey endpoint identity]
\label{p5:thm:sigma237-bailey-endpoint}
Define the Hikami--Habiro series \cite{Hikami2005,LovejoyOsburnStorzer} by
\[
 H(Q)=\sum_{n\ge0}Q^{-n(n+2)}(Q^{n+1};Q)_{n+1}
     =(1-Q)J_{\Sigma(2,3,7)}(Q)
\]
and
\[
 F_N(Q)=\sum_{0\le n\le14N}
         \chi(n)Q^{(n^2-1)/168}.
\]
The specialized finite Bailey identity also gives the literal polynomial
formula
\begin{equation}
 \begin{aligned}
 F_N(Q)&=\sum_{k=0}^{N-1}s_k(Q),
 \qquad\\
 s_k(Q)&=
 \begin{cases}
 0,&k\equiv1\pmod3,\\
 (-1)^{k+\lfloor(4k+1)/3\rfloor}
 Q^{(7k^2+k)/6}(1-Q^{2k+1}),&k\not\equiv1\pmod3.
 \end{cases}
 \end{aligned}
 \label{p5:eq:sigma237-bailey-polynomial-kernel}
\end{equation}
Then, for every primitive \(\zeta_N^M\),
\[
 F_N(\zeta_N^M)=-(\zeta_N^M)^{-1}H(\zeta_N^M),
\]
and
\[
 \operatorname{Rad}_{Q\to\zeta_N^M}F(Q)
 =-2(\zeta_N^M)^{-1}H(\zeta_N^M).
\]
Consequently
\[
 \operatorname{Rad}_{Q\to\zeta_N^M}\widehat Z_0(Q)
 =2\bigl((\zeta_N^M)^{1/2}-(\zeta_N^M)^{-1/2}\bigr)
  \operatorname{Ev}_{\zeta_N^M}J_{\Sigma(2,3,7)}.
\]
\end{theorem}

\begin{proof}
The finite Bailey identity fixes the endpoint kernel; the plumbing
formula fixes the block prefactor.  We keep these two normalizations
separate until the final factorization.

The Bailey pair and its polynomial identity in
\cite{LovejoyOsburnStorzer}, specialized to its parameter \(p=1\), give the finite
matched-order equality.  The theorem and its displayed Eichler-integral
identity in the same source identify
\[
 \widetilde\Phi_{(2,3,7)}^{(1,1,1)}(\tau)=Q^{1/168}F(Q)
\]
and its radial theorem gives the second equality on the declared lifted
cusp.  The plumbing-block formula of
\cite[Proposition~4.8, equation~(56), and Table~1]{GukovManolescu} identifies
\(Q^{1/2}F\) with the full block.  Finally,
\[
 -2Q^{-1/2}H(Q)
 =-2Q^{-1/2}(1-Q)J(Q)
 =2(Q^{1/2}-Q^{-1/2})J(Q),
\]
which proves the last formula with no unfixed square-root sign.
\end{proof}

For a sequence of polynomials to converge in the Habiro completion, its
residue must eventually stabilize modulo every fixed \((Q)_n\).  Agreement
only at the root whose order matches the truncation index does not imply
this compatibility.

\begin{theorem}[The raw Bailey family is not a common projective tower]
\label{p5:thm:raw-bailey-not-projective}
The full sequence \(F_N\) is not Cauchy in the Habiro topology.  No
subsequence has the required coordinate \(-Q^{-1}H(Q)\) eventually at both
the roots of orders \(2\) and \(3\).  Thus the matched-order identity does
not itself produce common cyclotomic approximants.
\end{theorem}

\paragraph{Two root coordinates obstruct a common tower.}
To disprove a common projective tower, it is enough to inspect two root
coordinates of the exact finite kernel.  Translation gives a periodic
summand sequence at each root; the cumulative tables show that the required
order-two and order-three residues occur in disjoint congruence classes.
This obstructs eventual correctness at both roots simultaneously.  It leaves
open the possibility of subsequences that stabilize to other values.

\begin{proof}
\emph{The order-two root test.}
We use the exact kernel
\eqref{p5:eq:sigma237-bailey-polynomial-kernel}.  At $Q=-1$, translation
by $12$ preserves the support condition, changes the sign exponent by
$12+16=28$, changes $(7k^2+k)/6$ by $28k+170$, and changes $2k+1$ by
$24$.  Hence $s_{k+12}(-1)=s_k(-1)$.  The twelve summands are
\[
 2,0,2,2,0,2,-2,0,-2,-2,0,-2,
\]
whose sum is zero.  Their cumulative sums give the complete exact table
\begin{equation}
\begin{array}{c|rrrrrrrrrrrr}
N\bmod12&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
F_N(-1)&0&2&2&4&6&6&8&6&6&4&2&2.
\end{array}
\label{p5:eq:sigma237-order-two-table}
\end{equation}
Thus the value is the required $F_2(-1)=2$ precisely for
\[
 N\bmod12\in\{1,2,10,11\}.
\]

\emph{The order-three root test.}
Now let $\omega^2+\omega+1=0$.  Translation by $18$ changes the sign
exponent by $18+24=42$, changes $(7k^2+k)/6$ by $42k+381$, a multiple of
$3$, and changes $2k+1$ by $36$.  Therefore
$s_{k+18}(\omega)=s_k(\omega)$.  Direct reduction of this one symbolic
$18$-term block has zero sum, and its cumulative sums are
\begin{equation}
\begin{array}{c|rrrrrr}
N\bmod18&0&1&2&3&4&5\\ \hline
F_N(\omega)&0&1-\omega&1-\omega&2+\omega&4+2\omega&4+2\omega\\[1mm]
N\bmod18&6&7&8&9&10&11\\ \hline
F_N(\omega)&6+3\omega&7+5\omega&7+5\omega&8+4\omega&7+5\omega&7+5\omega\\[1mm]
N\bmod18&12&13&14&15&16&17\\ \hline
F_N(\omega)&6+3\omega&4+2\omega&4+2\omega&2+\omega&1-\omega&1-\omega.
\end{array}
\label{p5:eq:sigma237-order-three-table}
\end{equation}
The cycle returns to zero at $N\equiv0\pmod{18}$.  The required primitive
cube-root value is $F_3(\omega)=2+\omega$, attained precisely for
\[
 N\bmod18\in\{3,15\}.
\]
\emph{Incompatible congruence classes.}
Every member of the second set is \(3\) or \(9\pmod{12}\), disjoint from
the first set.  Therefore no subsequence is eventually correct at both
roots.  The nonconstant order-two cycle also prevents the full sequence
from being Habiro-Cauchy, since evaluation at a fixed root is eventually
constant for every Habiro-Cauchy sequence.  All reductions above take
place in $\Z[Q]/(Q+1)$ or $\Z[Q]/(Q^2+Q+1)$; an independent symbolic
calculation checks these displayed identities but is not a
replacement for them.
\end{proof}

The theorem does not say that every congruence subsequence fails to
stabilize.  Some stabilize to wrong values.  It says that no raw
subsequence is the desired common tower.

\subsection{Two sharp obstructions to a universal disk map}

For \(|Q|<1\), put
\[
 (Q;Q)_\infty=\prod_{n\ge1}(1-Q^n).
\]

\begin{proposition}[Radial endpoints do not determine a disk series]
\label{p5:prop:radial-endpoints-nonunique}
For every \(P(Q)\in\C[Q]\), every \(\Delta\in\Q\), and every root of
unity \(\xi\),
\[
 \operatorname{Rad}_{Q\to\xi}
 Q^\Delta P(Q)(Q;Q)_\infty=0
\]
on any fixed lifted branch.  Hence a disk function \(G\) and
\[
 G(Q)+Q^\Delta P(Q)(Q;Q)_\infty
\]
have the same radial values at all roots whenever those values exist.
Therefore the endpoint theorem cannot reconstruct
\(\widehat Z_\Gamma(Q)\) from \(J_M\).
\end{proposition}

\begin{proof}
 The eta transformation law gives exponential decay of the infinite product
along every fixed lifted radial approach.  Polynomial and rational-power
factors stay bounded there, so they cannot detect the added flat term.  Thus
radial endpoint data are compatible with many different disk functions.

Write \(\xi=e^{2\pi ih/r}\), \((h,r)=1\), and
\(\tau=h/r+it/(2\pi)\), so \(Q=e^{2\pi i\tau}\).  Choose
\(\gamma\in\operatorname{SL}_2(\Z)\) whose lower row is \((r,-h)\).  Then
\[
 \operatorname{Im}(\gamma\tau)=\frac{2\pi}{r^2t}.
\]
The Dedekind eta transformation law and
\((Q;Q)_\infty=Q^{-1/24}\eta(\tau)\) give
\[
 |(Q;Q)_\infty|
 =O\!\left(t^{-1/2}
  \exp\!\left[-\frac{\pi^2}{6r^2t}\right]\right).
\]
This tends to zero faster than every power of \(t\).  On the fixed branch,
\(Q^\Delta\) and \(P(Q)\) remain bounded, proving the vanishing and its
additive consequence.
\end{proof}

\begin{corollary}[No global polynomial-preserving Habiro-to-disk ring map]
\label{p5:cor:no-global-habiro-disk-map}
There is no continuous ring homomorphism
\[
 \widehat{\Z[Q]}_{\mathrm H}\longrightarrow\Z[[Q]]
\]
from the Habiro topology to the \(Q\)-adic topology that restricts to the
identity on \(\Z[Q]\).
\end{corollary}

This is the ring-map corollary of the stronger canonical companion theorem
\cite[Theorem~2.2]{MarkedHeegaardBoundaryModules2026}, which rules out
even a continuous additive map
fixing the polynomial subring.  The theorem compares completion topologies;
it does not obstruct the separately supplied radial data in
Theorem~\ref{p5:thm:heegaard-habiro-zhat-radial}.

\begin{scopefirewall}[Exact closure and remaining boundary]
\label{p5:firewall:radial-comparison-scope}
The radial endpoint equality is proved for negative-definite unimodular
plumbing trees satisfying \eqref{p5:eq:murakami-leaf-condition}, in every
Heegaard genus.  The \(\Sigma(2,3,7)\) Bailey identity gives a second exact
route to the same endpoint and also proves that its raw matched-order
polynomials are not a common Habiro tower.  No result in this section gives
a generic boundary state, a natural Habiro-to-disk homomorphism, a disk
series for arbitrary three-manifolds or arbitrary plumbings, a non-IHS
vector of blocks, or equality of disk series from equality of their radial
endpoints.
\end{scopefirewall}

%% file: P5/sections/06_refinement_frontier.tex
\section{The refined scalar vacuum and its limitations}
\label{p5:refinement-frontier}

The ordinary closed theorem leaves a narrower refined question: which scalar
vacuum survives after an additional refinement parameter is introduced?  This
section records the corrected scalar statement and separates it from the
unproved refined state-space and arbitrary-genus claims.

\subsection{The scalar refined vacuum}

Let \(x\) be the multiplicative holonomy variable.  Fix branches of
$Q^{1/4}$ and $x^{1/2}$, equivalently a finite cover of
$(\C^*)^2$.  For each integer $\nu\ge0$, the scalar below belongs to the
following monomial multiple of the polynomial ring \(\Z[Q,x]\):
\begin{equation}
 Q^{-\nu(\nu+1)/4}x^{-(\nu+1)/2}\Z[Q,x]
 \subset \Z[Q^{\pm1/4},x^{\pm1/2}].
 \label{p5:eq:refined-fixed-cover-target}
\end{equation}
As a $Q$-disk object it is holomorphic only after removal of the displayed
monomial prefactor; no regularity of the raw expression at $Q=0$ is asserted.

Use the rank-one Aganagic--Shakirov refinement parameter
\cite{AganagicShakirov}
\[
 t_{\rm AS}=Q^B,
 \qquad B=\nu+1,
\]
so the ordinary theory is \(B=1\), equivalently \(\nu=0\).  If the refinement
variable is \(u=Q^\nu\), then \(t_{\rm AS}=Qu\).  Equivalently,
\(B=\beta_{\rm AS}\) and \(\nu=\beta_{\rm AS}-1\), where
\(\beta_{\rm AS}\) is the exponent in the source convention
\(t=Q^{\beta_{\rm AS}}\).  In \(t_{\rm AS}\) and \(\beta_{\rm AS}\), the subscript refers
to Aganagic--Shakirov; the matrix superscript \(\mathrm{AS}\) in
Section~\ref{p5:ch:poincare-certificate} refers instead to
Arthamonov--Shakirov.  The shift by one is essential: omitting it moves the
unrefined point and corrupts the cap normalization.

The refined mapping-class matrices are projective, so their diagonal twist
is initially determined only up to a common nonzero scalar.  Write a raw
projective representative as $T_j^{\rm proj}$ and fix the vacuum
normalization by
\begin{equation}
 \widetilde T_j:=\frac{T_j^{\rm proj}}{T_0^{\rm proj}}
     =Q^{-j^2/4}t_{\rm AS}^{-j/2}.
 \label{p5:eq:refined-vacuum-normalized-twist}
\end{equation}
Only $\widetilde T$ is used below; no assertion that the raw projective
representative has $T_0^{\rm proj}=1$ is needed.
This is the operator denoted $T$ in \cite{ArthamonovShakirov}; their
positive genus-two $A$-curve twist is $T^{-1}$.  Thus the negative
exponents in \eqref{p5:eq:refined-vacuum-normalized-twist} are a declared
twist-direction convention, not an unrecorded inversion.

For \(\nu\in\Z_{\geq0}\), define
\[
 C_\nu(x;Q)
 =Q^{-\nu(\nu+1)/4}x^{-(\nu+1)/2}(x;Q)_{\nu+1}.
\]
We write \(\Delta_{Q,t}(x)\) for the rank-one refined Weyl denominator
in the solid-torus wavefunction convention of \cite{AganagicShakirov}.

\begin{theorem}[Scalar refined solid-torus vacuum]
\label{p5:scalar-refined-vacuum}
For every \(\nu\geq0\), with \(B=\nu+1\),
\[
 \boxed{
 C_\nu(x;Q)
 =\Delta_{Q,Q^B}(x)
 =\prod_{m=0}^{B-1}
  \left(Q^{-m/2}x^{-1/2}-Q^{m/2}x^{1/2}\right).}
\]
Consequently \(C_\nu\), in the fixed-cover target
\eqref{p5:eq:refined-fixed-cover-target}, is the wavefunction of the scalar Macdonald vacuum
state \(\lvert0\rangle\), and the vacuum-normalized refined twist acts on
that state by \(\widetilde T_0=1\).
\end{theorem}

\begin{proof}
Factor the \(m\)-th term as
\[
 Q^{-m/2}x^{-1/2}(1-Q^m x).
\]
Multiplication over \(0\leq m\leq B-1\) gives
\[
 Q^{-B(B-1)/4}x^{-B/2}(x;Q)_B.
\]
Substituting \(B=\nu+1\) gives exactly \(C_\nu(x;Q)\).  In the
solid-torus construction of \cite{AganagicShakirov}, the Macdonald
wavefunction of the state labeled by \(j\) is
\(\Delta_{Q,t_{\rm AS}}M_j\), where \(M_j\) is the rank-one Macdonald
polynomial with representation label \(j\).  Since \(M_0=1\), the displayed product is
the wavefunction of \(\lvert0\rangle\).  Dividing the raw projective twist
by its common vacuum scalar as in
\eqref{p5:eq:refined-vacuum-normalized-twist} gives
\(\widetilde T_0=1\).
\end{proof}

\begin{warning}[Retracted support-rank inference]
\label{p5:retracted-support-rank}
The \(\lfloor(\nu+3)/2\rfloor\) orbits obtained by pairing opposite
holonomy exponents in the Laurent expansion of \(C_\nu\) do not count
vacuum states.  They group monomial terms in one
holonomy wavefunction.  The representation-label basis is the Macdonald
basis, not the monomial basis.  Thus the previously circulated support-rank
inference that these orbits
force a vector-valued vacuum, together with its asserted minimal rank, is
retracted.
\end{warning}

A refinement taking values in a vector space or an invertible coefficient
module may still require additional geometric or analytic input, such as
defects, a choice of polarization, or an independently constructed disk
transform.  The theorem only says that such an enhancement is not forced by
the Laurent support of the solid-torus cap.

\subsection{A formal split coefficient object}

Put \(Q=A^4\), \(u=T^2\), and
\(\Lambda_{\rm ref}=\Z[A,T]\).  Here \(T\) is a coefficient variable,
distinct from the twist operator \(\widetilde T\) above.  Define
\[
 \widehat\Lambda_{\rm ref,disk}
 =\varprojlim_r\Lambda_{\rm ref}/(A,T)^r,
 \qquad
\widehat\Lambda_{\rm ref,cyc}
 =\varprojlim_N\Lambda_{\rm ref}/((Q;Q)_N).
\]
Define the joint coefficient object by the product-ideal system
\[
 \widehat\Lambda_{\rm ref,joint}
 =\varprojlim_{r,N}
 \Lambda_{\rm ref}/\bigl((A,T)^r((Q;Q)_N)\bigr).
\]

\begin{proposition}[Formal split coefficient object]
\label{p5:split-refined-coefficients}
There is a canonical coefficient-ring isomorphism
\[
 \boxed{
 \widehat\Lambda_{\rm ref,joint}
 \cong
 \widehat\Lambda_{\rm ref,disk}
 \times
 \widehat\Lambda_{\rm ref,cyc}.}
\]
\end{proposition}

\begin{proof}
The polynomial \((Q;Q)_N=(A^4;A^4)_N\) is congruent to one modulo \(A\),
hence is a unit modulo every \((A,T)^r\).  Therefore the two stage ideals are comaximal.
The Chinese remainder theorem gives the finite-stage product, compatibly in
\(r\) and \(N\); passage to inverse limits gives the result.
\end{proof}

\begin{scopefirewall}[Limits of the formal product decomposition]
\label{p5:formal-refined-crt-firewall}
The displayed isomorphism is an algebraic decomposition of the stated
product-ideal inverse limit.  It does not make the specialization
\(u=Q^\nu\), with \(u=T^2\), continuous on the disk factor.  At the
unrefined point \(\nu=0\), that specialization requires \(T^2\mapsto1\),
whereas \(T^2\) is topologically nilpotent in the \((A,T)\)-adic topology.
Its powers therefore converge to zero while their images are all one.
Consequently the map is
discontinuous already at \(\nu=0\).  No generic refined coefficient
topology, unrefined-limit theorem, or disk/cyclotomic comparison follows from
Proposition~\ref{p5:split-refined-coefficients}.
\end{scopefirewall}

\begin{scopefirewall}[Viability is not construction]
\label{p5:refined-viability-firewall}
The scalar-vacuum identity proves that a scalar refined target is not ruled
out by the cap.  It does not construct generic-\((Q,t)\) recoupling, refined
slide descent, a refined Hopf/\(S\) row, anomaly cancellation, stabilization,
or an independently identified disk block.
\end{scopefirewall}

\begin{scopefirewall}[No radial shortcut]
\label{p5:no-radial-refined-shortcut}
Neither exact finite-root values nor a cyclotomic refined element determine a
monomial-prefactored refined disk block on a fixed cover.  The disk coordinate must be constructed or
identified independently; the unrefined polynomial-identity no-go remains in
force after adding a refinement parameter.
\end{scopefirewall}

The scalar identity and formal product decomposition are the complete refined output of this
paper.  Generic recoupling, slide descent, caps, anomaly cancellation, and
arbitrary-genus coherence remain outside its scope.

%% file: P5/sections/07_output_and_limits.tex
\section{Closed outputs, scope, and limitations}
\label{p5:sec:output-limits}

The paper produces four kinds of output: capped finite-root scalars, their
Habiro lift, restricted radial endpoints of independently defined plumbing
blocks, and the corrected scalar refinement.  The Poincar\'e benchmark fixes
the marked orientation, finite scalar, distinguished compatible lift, and
exceptional endpoint; it is not a general reconstruction of disk data.

\begin{enumerate}
\item On the unimodular-$C_\phi$ locus, the capped finite-root scalar
uses \(\mathcal D_p\) for the finite-level total quantum dimension,
\(\rho^{\mathrm{Hdg}}_{g,p}(\widetilde\phi)\) for the Heegaard operator,
and \(\mathcal A^{\mathrm{std}}_{g,p}\) for the resulting normalized closed
scalar.  In particular, the letter \(A\) in this scalar's name is not a
skein or root parameter.  Explicitly,
\[
 \mathcal A^{\mathrm{std}}_{g,p}(\phi)
 =\mathcal D_p^{g-1}
  \langle0|\rho^{\mathrm{Hdg}}_{g,p}(\widetilde\phi)|0\rangle
\]
is a normalized closed invariant at every odd prime $p\ge5$.
\item The closed scalar descends to
$J_{M_\phi}\in\widehat{\Z[Q]}_{\mathrm H}$, independent of the Heegaard
genus and marking.  Its polynomial truncations provide simultaneous finite-root and Ohtsuki control.
\item If the same oriented manifold is represented by a negative-definite
unimodular plumbing tree satisfying
\eqref{p5:eq:murakami-leaf-condition}, the independently defined disk block
has radial endpoint prescribed by $J_{M_\phi}$ through
\cref{p5:thm:heegaard-habiro-zhat-radial}.
\item In the refined rank-one calculation, the scalar vacuum
is $C_\nu(x;Q)=\Delta_{Q,Q^{\nu+1}}(x)$.  It fixes the shifted refinement
parameter and the scalar cap normalization; it does not construct a refined
modular functor.
\end{enumerate}

Each output has a specific reconstruction limit.
A closed scalar does not reconstruct an
uncapped boundary state.  A Habiro element has evaluations at roots but no
canonical disk value.  Radial endpoint equality does not imply equality of
disk series.  The product of finite-root cotests is not the continuous dual
of the product of primal state spaces.  Finally, the unimodular block
$C_\phi$ detects the integral-homology-sphere locus but does not classify the
closed manifold or determine its quantum invariant.

\begin{scopefirewall}[Exact boundary of the paper]
\label{p5:firewall:paper-output}
No theorem in this paper supplies any of the following:
\begin{enumerate}
\item a Habiro-valued or disk-valued uncontracted state for every surface;
\item a block vector for rational homology spheres or manifolds with
      positive first Betti number;
\item a radial theorem outside the exact plumbing and leaf hypotheses of
      \cref{p5:thm:murakami-radial-source};
\item a uniqueness principle recovering a disk series from its root
      endpoints;
\item a continuous ring map from the full Habiro completion to the
      $Q$-adic disk completion that fixes polynomials;
\item a refined representation, recoupling calculus, slide theorem, cap,
      anomaly, or stabilization theorem in arbitrary genus.
\end{enumerate}
\end{scopefirewall}

The Poincar\'e lift uses additional manifold-specific disk data, whereas the
$\Sigma(2,3,7)$ Bailey identity has the correct endpoint but no matched-order
projective tower.  Habiro descent is therefore a Heegaard realization of the
known unified invariant, and the radial statement is the attributed
composition in Murakami's exact range.  The independent boundary results are
the completion/no-map, endpoint-nonuniqueness, Bailey-tower, and
refined-vacuum statements.